\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{setting}[theorem]{Setting}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\Fq}{\mathbb{F}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ba}{\mathbf{a}}
\newcommand{\bw}{\mathbf{w}}
\DeclareMathOperator{\Bohr}{Bohr}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Fej}{Fej}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\title{An Application of Fourfold Almost Periodicity to Invariant Equations}
\author{Tomasz Ko\'sciuszko\thanks{Faculty of Mathematics and Computer Science, Adam Mickiewicz University, Pozna\'n, Poland.\\
\texttt{tomasz.kosciuszko@amu.edu.pl}}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Hosseini, Kelley and Lovett recently showed that in $\Fq_2^n$ the fourfold convolution of a set of density $\alpha$ is almost
invariant under a subspace of codimension $O(\log^2(1/\alpha))$. Their argument relies on the identity $3t=t$. We prove an
analogue in every finite abelian group, in the local form relative to Bohr sets needed for density increment arguments. The
new ingredient is an estimator in which batches of samples carry integer weights. A dyadic telescoping moves the
uncancellable first-order error onto a single batch, where it is negligible.

As a consequence, $4A-4A$ contains a Bohr set of rank $O(\log^2(1/\alpha))$, and in $\Fq_p^n$ a subspace of codimension
$O(\log^2(1/\alpha))$, uniformly in $p$. We also show that if $A\subseteq\{1,\dots,N\}$ has no non-trivial solutions to a
translation-invariant equation in at least eight variables, then $|A|\le N\exp(-c(\log N)^{1/3}/\log\log N)$. This improves
Schoen's exponent $1/5$.
\end{abstract}

{\small\raggedright\noindent\textit{2020 Mathematics Subject Classification.} 11B30, 11B25, 11P70, 05D40.\par
\par}

\section{Introduction}

\subsection{Translation-invariant equations}

Let $k\ge3$ and let $\ba=(a_1,\dots,a_k)$ be nonzero integers with $a_1+\dots+a_k=0$. The equation
\begin{equation}\label{eq:main}
a_1x_1+a_2x_2+\dots+a_kx_k=0
\end{equation}
is \emph{translation-invariant}: if $(x_1,\dots,x_k)$ is a solution, then so is $(x_1+t,\dots,x_k+t)$ for every $t$, and in
particular all constant tuples are solutions. Following Ruzsa~\cite{Ruz93}, we study the largest size $r_\ba(N)$ of a set
$A\subseteq[N]=\{1,\dots,N\}$ which contains no solution of~\eqref{eq:main} with pairwise distinct $x_1,\dots,x_k$. A set
without non-trivial solutions, in any of the usual senses of the word, contains in particular no solution with pairwise
distinct coordinates, so upper bounds for $r_\ba(N)$ are the strongest form of such results.

The best known example is the equation $x_1+x_2=2x_3$, whose solutions with distinct coordinates are three-term arithmetic
progressions. Roth~\cite{Rot53} proved that $r_\ba(N)=o(N)$ in this case. The current record, following the breakthrough of
Kelley and Meka~\cite{KM23}, is $r_\ba(N)\le N\exp(-c(\log N)^{1/9})$, due to Bloom and Sisask~\cite{BS23b} (see
also~\cite{BS23a}). In the other direction, Behrend's construction~\cite{Beh46} gives $r_\ba(N)\ge N\exp(-C\sqrt{\log N})$.

For $k\ge4$ the behaviour depends on the coefficients. If they can be split into two disjoint subfamilies each summing to
zero, as for $x_1+x_2=x_3+x_4$, then solution-free sets are polynomially sparse: Ruzsa~\cite{Ruz93} showed that
$r_\ba(N)\ll N^{1/g}$, where the \emph{genus} $g$ is the largest number of disjoint subfamilies of $(a_1,\dots,a_k)$ with
zero sum. The interesting case is therefore that of genus one. It includes the \emph{convex equations}
\[
a_1x_1+\dots+a_{k-1}x_{k-1}=(a_1+\dots+a_{k-1})\,x_k,\qquad a_1,\dots,a_{k-1}>0,
\]
for which Behrend's construction still applies (see~\cite{Ruz93,Sch23}) and gives the lower bound
$r_\ba(N)\ge N\exp(-C_\ba\sqrt{\log N})$. The central problem is to bring the upper bounds close to this.

Density increment arguments in the spirit of Roth, Bourgain and Sanders~\cite{Rot53,Bou99,San11} were adapted to
translation-invariant equations by Bloom~\cite{Blo12}. Bounds of the form $N\exp(-c(\log N)^{\theta})$ were then obtained
by Schoen and Shkredov~\cite{SSh14} for equations in at least six variables, with $\theta=1/7-o(1)$, and by Schoen and
Sisask~\cite{SS16} for the equation $x+y+z=3w$, with $\theta=1/7$. Ko\'sciuszko~\cite{Kos25} obtained
$\theta=1/(6+2^{-m})$ for equations in $k\ge4\cdot3^m+2$ variables, and Schoen~\cite{Sch23,Sch24} proved that
\begin{equation}\label{eq:schoen}
r_\ba(N)\le N\exp\bigl(-c_\ba(\log N)^{1/5+o(1)}\bigr)\qquad(k\ge4),
\end{equation}
first for the equation $x+y+z=3w$~\cite{Sch23} and then for all translation-invariant equations in at least four
variables~\cite{Sch24}. Schoen also pointed out that his method could reach the Behrend bound if the underlying
almost-periodicity estimates were improved sufficiently~\cite{Sch24}. Table~\ref{tab:bounds} summarizes these results
together with ours.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Equations & Exponent $\theta$ & Reference\\
\midrule
$x_1+x_2=2x_3$ & $1/9$ & \cite{KM23,BS23b}\\
$k\ge6$ & $1/7-o(1)$ & \cite{SSh14}\\
$x+y+z=3w$ & $1/7$ & \cite{SS16}\\
$k\ge4\cdot3^m+2$ & $1/(6+2^{-m})$ & \cite{Kos25}\\
$k\ge4$ & $1/5+o(1)$ & \cite{Sch23,Sch24}\\
$k\ge4$ & $1/4+o(1)$ & Corollary~\ref{cor:quarter}, via \cite{Fei26,HKL26} and \cite{Sch24}\\
$k\ge8$ & $1/3+o(1)$ & Theorem~\ref{thm:main}\\
\midrule
Convex equations (lower bound) & $1/2$ & \cite{Beh46}\\
\bottomrule
\end{tabular}
\caption{Upper bounds of the form $r_\ba(N)\le N\exp(-c(\log N)^{\theta})$ for translation-invariant equations in $k$
variables (of interest for equations of genus one), and the Behrend lower bound
$r_\ba(N)\ge N\exp(-C(\log N)^{1/2})$ for convex equations.}
\label{tab:bounds}
\end{table}

\subsection{Density increments and almost-periodicity}\label{sec:intro-strategy}

All bounds above for $k\ge4$ come from density increment arguments on Bohr sets, and their quality is governed by
\emph{almost-periodicity} estimates for convolutions. We recall the mechanism in the form used by
Schoen~\cite{Sch23,Sch24}, since we follow the same scheme.

Suppose that $A$ has relative density $\alpha$ in a regular Bohr set $B$ (after embedding $[N]$ into $\Z/p\Z$), and that $A$
contains no solutions. Restricting to suitable narrower Bohr sets, one forms two sums of independent random elements of
$A$, one for each side of the equation, with values in a common region $W$. As $A$ has no solutions, the two sums
essentially never coincide, and it follows that one of them is \emph{concentrated}: with probability $0.99$ it lies in a set
of size at most $0.55|W|$. (If one side takes few values we take that side; otherwise the other side must avoid most of
these values.) Write the concentrated sum as $X+Y_1+\dots+Y_b$, with $X$ uniform on a \emph{broad} slice $A_*$ of $A$ of size
about $\alpha|W|$ and $Y_i$ uniform on \emph{narrow} slices $P_i$. We obtain a convolution
\[
F=\mu_{A_*}*\mu_{P_1}*\dots*\mu_{P_b}*\one_L,\qquad F(0)\ge0.99,\qquad |L|\le0.55|W|.
\]
Let $T$ be a Bohr set of \emph{almost-periods} of $F$, that is, $|F(t)-F(0)|\le0.01$ for $t\in T$. Then
$(F*\mu_T)(0)\ge0.98$. On the other hand $(F*\mu_T)(0)\le|L|\,\|\one_{A_*}*\mu_T\|_\infty/|A_*|$, so $A$ has density at
least $1.5\alpha$ on some translate of $T$. The price of this density increment is the rank of $T$, since the next step
takes place inside $T$.

Schoen's crucial refinement is to let the price depend on the size of the gain. One smooths repeatedly, with geometrically
decreasing thresholds, and stops as soon as a density gain is visible. As long as no gain is visible, the measure being
smoothed is spread out, and spread-out measures are cheaper to smooth. Suppose that a step which increases $\log\alpha$ by
$t$ costs rank about $u^{a}t^{b}$, where $u=\log(e/\alpha)$ and $b\ge1$. The gains add up to at most $U=\log(e/\alpha_0)$,
where $\alpha_0$ is the initial density, so the final rank is at most about $\sum_iu_i^at_i^b\le U^a(\sum_it_i)^b\le U^{a+b}$.
Each step also shrinks the radius by a factor $(dU)^{O(1)}$, and there are $O(U)$ steps. The iteration must stop once the
Bohr set has fewer than $(d/\alpha)^{O(d)}$ elements. Since a Bohr set of rank $d$ and radius $\rho$ in $\Z/p\Z$ has at least
$(\rho/2\pi)^dp$ elements, this leads to $\log N\le U^{a+b+1+o(1)}$, that is, to an upper bound of the form
$N\exp(-(\log N)^{1/(a+b+1)-o(1)})$.

Schoen's argument uses a local almost-periodicity theorem of Schoen--Sisask type (see~\cite[Theorem~5.4]{SS16}
and~\cite[Theorem~7]{Sch23}) whose rank cost is $\eps^{-2}v^3\log K$, up to logarithmic factors. Here $K$ bounds the
doubling of the narrow slices relative to the Bohr set
$S$ in which the almost-periods are sought, so that $\log K\approx u$, and $v$ measures how concentrated the measure being
smoothed is on the scale of $W$; in the iteration $v\approx t$. This gives $(a,b)=(1,3)$ and the exponent $1/5$
in~\eqref{eq:schoen}.

Such theorems go back to Croot and Sisask~\cite{CS10}. One replaces the uniform measures $\mu_{P_i}$ by empirical measures
of a few random samples. Translating all samples by a common $s\in S$ translates the resulting approximation of $F$ by $s$,
and since $P_i+S$ is not much larger than $P_i$, a counting argument shows that a dense set of shifts leaves the
approximation essentially unchanged. Chang's lemma~\cite{Cha02}, in the local form due to Sanders~\cite{San12a}, then turns
this set of shifts into a Bohr set. Each sample costs about $\log K$ in rank, so the rank is essentially the number of
samples times $\log K$.

Two recent papers reduced the number of samples, motivated by the Bogolyubov--Ruzsa lemma. Fei~\cite{Fei26} showed, by a
martingale refinement of the Croot--Sisask method, that $2A-2A$ contains a Bohr set of rank $O(\log^3(2/\alpha))$ whenever
$A$ has density $\alpha$ in a finite abelian group, improving the bound $O(\log^4(2/\alpha))$ of Sanders~\cite{San12b}. More
generally, he proved an asymmetric twofold estimate~\cite[Theorem~1.8]{Fei26} (stated there in $\Fq_2^n$), whose cost is
linear in the sparsity parameter of one factor and quadratic in that of the other. Hosseini, Kelley and Lovett~\cite{HKL26} obtained twofold bounds of the
same strength by combining the Croot--Sisask method with an exponential approximation argument, which they attribute to Lee.
They also showed that in $\Fq_2^n$ the fourfold convolution $\mu_A*\mu_A*\mu_A*\mu_A$ is almost invariant under a subspace of
codimension $O(\eps^{-2}\log^2(2/\alpha))$~\cite[Theorem~3]{HKL26}, and that some loss is unavoidable: for every fixed $k$,
almost invariance of $k$-fold convolutions cannot in general be achieved with codimension below
$c\log^{k/(k-1)}(1/\alpha)$~\cite[Theorem~4]{HKL26}.

In the accounting above, the twofold estimates give $(a,b)=(1,2)$, and inserting them into Schoen's argument yields the
exponent $1/4$ (Corollary~\ref{cor:quarter}). A fourfold estimate of the same strength would give $(a,b)=(1,1)$. However,
the fourfold argument of~\cite{HKL26} uses characteristic two in an essential way. The estimator there combines three
batches of samples so that the first-order sampling error cancels, and the cancellation involves a term in which samples
from all three batches are added together. Translating all samples by $s$ translates this term by $3s$, which is the same as
$s$ in $\Fq_2^n$ but not in $\Z/p\Z$. (Over $\Fq_p^n$, Hosseini, Kelley and Lovett obtain codimension
$O(p\,\eps^{-2}\log^2(2/\alpha))$.)

\subsection{Results}

Our main result is the following.

\begin{theorem}\label{thm:main}
Let $k\ge8$ and let $a_1,\dots,a_k$ be nonzero integers with $a_1+\dots+a_k=0$. There is $c=c(\ba)>0$ such that for all
sufficiently large $N$
\[
r_\ba(N)\le N\exp\Bigl(-c\,\frac{(\log N)^{1/3}}{\log\log N}\Bigr).
\]
\end{theorem}

For $k\ge8$ this improves the exponent in~\eqref{eq:schoen} from $1/5+o(1)$ to $1/3+o(1)$. For convex equations in at
least eight variables, the gap to the Behrend exponent $1/2$ shrinks from $3/10$ to $1/6$. The new input is a fourfold almost-periodicity estimate valid in
every finite abelian group, in the local form required by density increment arguments. The definitions concerning Bohr sets
are recalled in Section~\ref{sec:prelim}.

\begin{theorem}[Local almost-periodicity of fourfold convolutions]\label{thm:fourfold}
There are absolute constants $C,C'\ge1$ such that the following holds. Let $G$ be a finite abelian group, $S\subseteq G$ a
regular Bohr set of rank $d$ and radius $r$, $P_1,P_2,P_3\subseteq G$ nonempty sets, $L\subseteq G$, $\sigma$ a probability
measure on $G$, and $\eps\in(0,1]$. Let $W\subseteq G$ contain $\supp\sigma$ and $t-(L+P_1+P_2+P_3)$ for every $t\in S$, and
put
\[
v=\log\bigl(2|W|\,\|\sigma\|_\infty\bigr),\qquad M=\lceil C'v/\eps^2\rceil.
\]
Suppose that $K\ge1$ is such that $|P_i+w\cdot S|\le K|P_i|$ for $i=1,2,3$ and all integers $w$ with $1\le|w|\le2M$. Then
there is a regular Bohr set $T\subseteq S$ with
\[
\rk T\le d+C\eps^{-2}v\log(2K),\qquad \frac{\eps^3r}{Cd^2v\log(2K)}\le\rad T\le r,
\]
such that $F=\sigma*\mu_{P_1}*\mu_{P_2}*\mu_{P_3}*\one_L$ satisfies $|F(t)-F(0)|\le\eps$ for every $t\in T$.
\end{theorem}

We also call Theorem~\ref{thm:fourfold} a \emph{three-summand} estimate. The measure $\sigma$ enters only through $v$, via
the exponential approximation of Section~\ref{sec:framework}, while the three summands $\mu_{P_1},\mu_{P_2},\mu_{P_3}$ are
sampled. The rank bound is linear in $v$. For comparison, the corresponding twofold estimate (Corollary~\ref{cor:twofold}; compare
\cite[Theorem~1.8]{Fei26} and~\cite[Theorem~2]{HKL26}) costs $\eps^{-4}v^2\log(2K)$, and the Schoen--Sisask
estimate~\cite[Theorem~5.4]{SS16} costs about $\eps^{-2}v^3\log(2K)$. In the symmetric global case ($\sigma=\mu_A$,
$P_i=A$, $S=W=G$) the rank is $O(\eps^{-2}\log^2(2/\alpha))$, as in~\cite[Theorem~3]{HKL26}. The price for working over the
integers is that the sets $P_i$ must have small doubling with respect to the dilates $w\cdot S$, $1\le|w|\le2M$, and not only
with respect to $S$. For Bohr sets this is harmless. If $P_i$ is a dense subset of a translate of a regular Bohr set $E$ of
rank $d$, and $S=E_\zeta$ with $\zeta\le1/(24dM)$, then each $P_i+w\cdot S$ lies in a translate of $E_{1+|w|\zeta}$, which
has at most $2|E|$ elements by regularity (see Lemma~\ref{lem:bohr} and Step~3 of the proof of
Proposition~\ref{prop:increment}). In the global case $S=G$ the hypothesis holds trivially with $K=|G|/\min_i|P_i|$.

The Bogolyubov--Ruzsa lemma~\cite{Bog39,Ruz94} asserts that sumsets such as $2A-2A$ contain large structured sets. If
$A\subseteq\Fq_p^n$ has density $\alpha$, then $2A-2A$ contains a subspace whose codimension is bounded in terms of $\alpha$.
In a general finite abelian group the role of subspaces is played by Bohr sets, whose rank should be bounded and whose
radius should be bounded below. In the global case our method gives the following result, in which the dependence on
$\alpha$ is quadratic in $\log(2/\alpha)$.

\begin{theorem}[A Bogolyubov--Ruzsa lemma for $4A-4A$]\label{thm:bogolyubov}
There are absolute constants $C,c>0$ such that the following holds. Let $G$ be a finite abelian group and let $A\subseteq G$
have density $\alpha>0$. There is a Bohr set $B=\Bohr(\Gamma,\rho)$ with
\[
|\Gamma|\le C\log^2(2/\alpha)\qquad\text{and}\qquad\rho\ge c\log^{-2}(2/\alpha)
\]
such that every $t\in B$ has at least $\frac12\alpha^8|G|^7$ representations $t=a_1+a_2+a_3+a_4-a_5-a_6-a_7-a_8$ with
$(a_1,\dots,a_8)\in A^8$. In particular $B\subseteq4A-4A$. Moreover, $B$ contains the subgroup
$\Gamma^\perp=\{t\in G:\gamma(t)=1\text{ for all }\gamma\in\Gamma\}$. If $\ell G=0$, then $\Gamma^\perp$ has index at most
$\ell^{|\Gamma|}$, and if $G=\Fq_p^n$, then $\Gamma^\perp$ is a subspace of codimension at most $|\Gamma|$.
\end{theorem}

The average over $t\in G$ of the number of such representations is $\alpha^8|G|^7$, so every element of $B$ is represented
at least half as often as an average element of $G$. The proof, in Section~\ref{sec:global}, is a short global version of
the proof of Theorem~\ref{thm:fourfold}. It gives the $L^1$ estimate $\|\tau_t(\mu_A^{*4})-\mu_A^{*4}\|_1\le\eps$ for all $t$
in a Bohr set of rank $O(\eps^{-2}\log^2(2/\alpha))$ (Theorem~\ref{thm:global}), which is the analogue
of~\cite[Theorem~3]{HKL26} in every finite abelian group. The count of representations then follows from the
Cauchy--Schwarz inequality.

To our knowledge, Bogolyubov--Ruzsa bounds with $\log^2(2/\alpha)$ were previously known only in groups of bounded exponent.
In $\Fq_2^n$, where $4A-4A=8A$, the fact that $4A-4A$ contains a subspace of codimension $O(\log^2(2/\alpha))$ follows
from~\cite[Theorem~3]{HKL26}, and Polcyn, Reiher and Schoen~\cite[Theorem~1.1]{PRS26} showed that $6A-6A$ contains a
subspace of codimension at most $180\log^2(1/\alpha)$. They also showed that if $\ell G=0$, then $(2\ell+2)A-(2\ell+2)A$
contains a subgroup of index $\exp(O_\ell(\log^2(1/\alpha)))$~\cite[Theorem~5.1]{PRS26}. By Theorem~\ref{thm:bogolyubov},
the smaller set $4A-4A$ contains a subgroup of index at most $\ell^{C\log^2(2/\alpha)}$. For odd $p$, the method
of~\cite{HKL26} gives codimension $O(p\log^2(2/\alpha))$ in $\Fq_p^n$, while our bound does not depend on $p$. In general
finite abelian groups, the Bohr sets found in the smaller set $2A-2A$ have rank $O(\log^4(2/\alpha))$~\cite{San12b} and
$O(\log^3(2/\alpha))$~\cite{Fei26}. Ko\'sciuszko~\cite[Theorem~15]{Kos25} found subspaces of codimension
$O(\log^{3+2^{-j}}(1/\alpha))$ in the iterated sumsets $(4\cdot3^j)A$.

For fewer variables we only obtain the following, by inserting the twofold estimates of Fei and of Hosseini, Kelley and
Lovett into Schoen's argument. We make no claim of novelty for it, and include it because it follows from the proof of
Theorem~\ref{thm:main} with no additional work.

\begin{corollary}\label{cor:quarter}
Let $k\ge4$ and let $a_1,\dots,a_k$ be nonzero integers with $a_1+\dots+a_k=0$. There is $c=c(\ba)>0$ such that for all
sufficiently large $N$
\[
r_\ba(N)\le N\exp\Bigl(-c\Bigl(\frac{\log N}{\log\log N}\Bigr)^{1/4}\Bigr).
\]
\end{corollary}

\subsection{The integer-weight estimator}\label{sec:intro-idea}

We now explain the idea behind Theorem~\ref{thm:fourfold}. Let $f\colon G\to[-1,1]$ and let
\[
h(x)=\E f(x+y_1+y_2+y_3),
\]
where $y_1,y_2,y_3$ are independent and $y_i$ is uniform on $P_i$. In the argument of~\cite{HKL26}, recalled in
Section~\ref{sec:framework}, everything reduces to constructing a random function $\widetilde h$, depending on a small
number of independent samples from the sets $P_i$, with three properties: it is an unbiased estimator of $h$, its
fluctuations have exponentially small tails, and it is \emph{shift-equivariant}, meaning that moving the samples by suitable
multiples of $s$ translates $\widetilde h$ by $s$. Write $\mu_i=\mu_{P_i}$ and
\[
\cF(\xi_1,\xi_2,\xi_3)(x)=\sum_{y_1,y_2,y_3}f(x+y_1+y_2+y_3)\,\xi_1(y_1)\xi_2(y_2)\xi_3(y_3),
\]
so that $h=\cF(\mu_1,\mu_2,\mu_3)$, and let $\nu_i=\mu_i+\Delta_i$ be the empirical measure of $M$ independent samples from
$P_i$. The simplest estimator $\cF(\nu_1,\mu_2,\mu_3)$ has error $\cF(\Delta_1,\mu_2,\mu_3)$, of order $M^{-1/2}$, and this
leads to the twofold bound. Expanding by multilinearity, one checks that
\begin{equation}\label{eq:hkl-est}
\tfrac12\bigl(\cF(\nu_1,\mu_2,\mu_3)+\cF(\mu_1,\nu_2,\mu_3)+\cF(\mu_1,\mu_2,\nu_3)-\cF(\nu_1,\nu_2,\nu_3)\bigr)
\end{equation}
has no first-order error term, and hence fluctuations of order $1/M$; this is the estimator of~\cite[Lemma~11]{HKL26}. If
all samples are moved by $s$, the first three terms are translated by $s$, but the last one by $3s$.

To work over the integers we attach an integer \emph{weight} $w$ to each batch of samples and move its samples by $ws$. A
term $\cF(\xi_1,\xi_2,\xi_3)$ in which the empirical batches have weights $w_1,\dots,w_r$, the other slots carrying exact
measures, is then translated by $(w_1+\dots+w_r)s$, so only terms with $w_1+\dots+w_r=1$ may be used. Under this constraint
the first-order error can never be cancelled completely (Remark~\ref{rem:obstruction}). If $c_w$ denotes the total
coefficient with which the first-order errors of batches of weight $w$ appear, then $\sum_wwc_w=1$. What can be done is
to move the uncancelled error onto a batch of large weight. The weight patterns
\[
(2r,\ 1-2r)\qquad\text{and}\qquad(r,\ r,\ 1-2r)
\]
both sum to $1$. If the same batches are reused, the first-order errors of the corresponding terms differ by $A_{2r}-2A_r$,
where $A_w$ is the first-order error of a batch of weight $w$. Summing over $r=2^j$, $0\le j<J$, with coefficients
$2^{-j-1}$, the first-order errors telescope:
\[
A_1+\sum_{j=0}^{J-1}2^{-j-1}\bigl(A_{2^{j+1}}-2A_{2^j}\bigr)=2^{-J}A_{2^J}.
\]
Taking $2^J\approx M$ makes the remaining first-order term $O(1/M)$. Batches of weight $w$ consist of about $M/\sqrt{|w|}$
samples. This keeps the total number of samples $O(M)$, while the second-order errors still sum to $O(1/M)$. The price is
that shifts by $ws$ with $|w|\le2M$ must be controlled, which is the reason for the dilates $w\cdot S$ in
Theorem~\ref{thm:fourfold}. In the global case $S=G$ these shifts cost nothing, and this is why the proof of
Theorem~\ref{thm:bogolyubov} is short.

\subsection{What is new, and organization of the paper}

To make the attribution precise:
\begin{itemize}
\item The integer-weight estimator of Section~\ref{sec:estimator} is the main new ingredient. The three-summand estimate
(Theorem~\ref{thm:fourfold}) and the Bogolyubov--Ruzsa lemma for $4A-4A$ (Theorem~\ref{thm:bogolyubov}) follow from it. The
rest of the proof of Theorem~\ref{thm:fourfold}
(Section~\ref{sec:framework}) consists of local versions of arguments of Hosseini, Kelley and Lovett~\cite{HKL26}, together
with the Croot--Sisask counting argument~\cite{CS10} and Sanders' local version of Chang's lemma~\cite{San12a}. We give
complete proofs, because we need these results in a local and asymmetric form.
\item Theorem~\ref{thm:bogolyubov} extends Bogolyubov--Ruzsa bounds with $\log^2(2/\alpha)$, which to our knowledge were
previously known only in groups of bounded exponent~\cite{HKL26,PRS26}, to all finite abelian groups. It concerns $4A-4A$,
its constants are absolute, and in $\Fq_p^n$ it is uniform in $p$. Given the estimator, its proof
(Section~\ref{sec:global}) is the global argument of Hosseini, Kelley and Lovett~\cite{HKL26}. We give it in full because
it is short and shows the estimator at work without the localization needed for Theorem~\ref{thm:fourfold}. The count of
representations follows from the $L^1$ estimate by a standard use of the Cauchy--Schwarz inequality.
\item Theorem~\ref{thm:main} is new. Its proof (Section~\ref{sec:equations}) follows Schoen's density increment
strategy~\cite{Sch23,Sch24}, with one broad and three narrow variables on each side of the equation. We also use a small
technical variant of his iteration. Schoen passes at each stage from the smoothed measure to a set sampled from it
(see~\cite[Theorem~9]{Sch23}), while we carry the smoothed measure itself from one stage to the next. This is possible
because our estimates depend on the measure only through its maximum.
\item Corollary~\ref{cor:quarter} is a direct combination of~\cite{Fei26,HKL26} with~\cite{Sch23,Sch24}.
\item In Appendix~\ref{app:barrier} we check that the twofold obstruction of~\cite[Theorem~4]{HKL26} has an analogue in
$\Z/p\Z$ for Bohr sets of very small radius. This is a direct adaptation.
\end{itemize}
Section~\ref{sec:prelim} collects notation and standard facts. Section~\ref{sec:framework} develops the exponential
approximation framework and proves the twofold estimate. Section~\ref{sec:estimator} contains the new estimator and the
proof of Theorem~\ref{thm:fourfold}. Section~\ref{sec:global} treats the global case and proves
Theorem~\ref{thm:bogolyubov}. It uses the earlier sections only through Lemma~\ref{lem:estimator}, so a reader
interested mainly in Theorem~\ref{thm:bogolyubov} may read Sections~\ref{sec:bilinear} and~\ref{sec:estimator-construction}
(with Definition~\ref{def:estimator}) and then Section~\ref{sec:global}. Section~\ref{sec:equations} proves
Theorem~\ref{thm:main} and Corollary~\ref{cor:quarter}, and
Section~\ref{sec:remarks} discusses the limits of the method.

\section{Notation and preliminaries}\label{sec:prelim}

\subsection{Notation}

Throughout, $G$ is a finite abelian group with dual group $\widehat G$. We use counting measure on $G$. For
$f,g\colon G\to\CC$ we write
\[
\|f\|_q=\Bigl(\sum_x|f(x)|^q\Bigr)^{1/q},\qquad (f*g)(x)=\sum_yf(y)g(x-y),\qquad \widehat f(\gamma)=\sum_xf(x)\overline{\gamma(x)},
\]
and $\ip fg=\sum_xf(x)g(x)$ for real-valued $f,g$. Thus $\widehat{f*g}=\widehat f\,\widehat g$, and Parseval's identity
reads $\|f\|_2^2=|G|^{-1}\sum_{\gamma\in\widehat G}|\widehat f(\gamma)|^2$. We write $\tau_tf(x)=f(x+t)$, so that
$\widehat{\tau_tf}(\gamma)=\gamma(t)\widehat f(\gamma)$. Probability measures on $G$ are identified with their mass
functions. For nonempty $X\subseteq G$, $\mu_X=\one_X/|X|$ is the uniform probability measure on $X$. If $\mu$ is a
probability measure then $\|f*\mu\|_\infty\le\|f\|_\infty$. For $\eta>0$ and a measure $\mu$ let
$\Spec_\eta(\mu)=\{\gamma\in\widehat G:|\widehat\mu(\gamma)|\ge\eta\}$. For an integer $w$ and $X\subseteq G$ let
$w\cdot X=\{wx:x\in X\}$; and $X+Y$, $X-Y$ and $kX=X+\dots+X$ denote sumsets.

For a random variable $\xi$ and $q\ge1$ we write $\|\xi\|_{L^q}=(\E|\xi|^q)^{1/q}$. All logarithms are natural. The letters
$C,c$ denote positive absolute constants, possibly different at each occurrence, and $X\ll Y$ means $X\le CY$.

\subsection{Bohr sets}

\begin{definition}\label{def:bohr}
Let $\Gamma\subseteq\widehat G$ be nonempty and $\rho>0$. The \emph{Bohr set} with frequency set $\Gamma$ and radius $\rho$
is
\[
\Bohr(\Gamma,\rho)=\{x\in G:\ |1-\gamma(x)|\le\rho\ \text{ for all }\gamma\in\Gamma\}.
\]
Formally, a Bohr set $B$ consists of the data $(\Gamma,\rho)$ together with this set. Its \emph{rank} is $\rk B=|\Gamma|$,
its \emph{radius} is $\rad B=\rho$, and for $\lambda>0$ its \emph{dilate} is $B_\lambda=\Bohr(\Gamma,\lambda\rho)$.
Following~\cite[Definition~4.3]{SS16}, a Bohr set $B$ of rank $d$ is \emph{regular} if
\[
1-12d|\eta|\le\frac{|B_{1+\eta}|}{|B|}\le1+12d|\eta|\qquad\text{whenever }|\eta|\le\frac1{12d}.
\]
\end{definition}

For the trivial character $\gamma_0\equiv1$ and every $\rho>0$, $\Bohr(\{\gamma_0\},\rho)=G$ is a regular Bohr set of rank
one.

\begin{lemma}\label{lem:bohr}
Let $B=\Bohr(\Gamma,\rho)$ be a Bohr set of rank $d$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $B$ is symmetric and contains $0$. Moreover $B_\lambda+B_{\lambda'}\subseteq B_{\lambda+\lambda'}$ for all
$\lambda,\lambda'>0$, and $w\cdot B_\lambda\subseteq B_{|w|\lambda}$ for every nonzero integer $w$.
\item If $\rho\le2$, then $|B|\ge(\rho/2\pi)^d|G|$ and $|B_\delta|\ge(\delta/2)^{3d}|B|$ for $0<\delta\le1$.
\item There is $\lambda\in[\tfrac12,1]$ such that $B_\lambda$ is regular.
\item If $B$ is regular, $|\eta|\le1/(12d)$ and $x\in B_{|\eta|}$, then
$|(x+B)\mathbin{\triangle}B|\le24d|\eta|\,|B|$.
\item If $\phi$ is an automorphism of $G$, then $\phi(B)=\Bohr(\{\gamma\circ\phi^{-1}:\gamma\in\Gamma\},\rho)$ is a Bohr set
of the same rank and radius, $\phi(B_\lambda)=\phi(B)_\lambda$, and $\phi(B)$ is regular if $B$ is. In particular, this
applies to $\phi(x)=wx$ on $\Z/p\Z$ when $p\nmid w$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (ii) and (iii) are~\cite[Lemmas~4.2 and~4.4]{SS16} (see also~\cite[Section~4.4]{TV06}); part (iii) is due to
Bourgain~\cite{Bou99}. Part (i) follows from $|1-\gamma(x+y)|\le|1-\gamma(x)|+|1-\gamma(y)|$ and
$|1-\gamma(-x)|=|1-\gamma(x)|$, and (v) is immediate from the definitions. For (iv), part (i) gives
$B_{1-|\eta|}\subseteq B\cap(x+B)$ and $B\cup(x+B)\subseteq B_{1+|\eta|}$. Hence the symmetric difference has at most
$|B_{1+|\eta|}|-|B_{1-|\eta|}|\le24d|\eta|\,|B|$ elements.
\end{proof}

\begin{lemma}[Local Chang lemma, Sanders~\cite{San12a}; see~{\cite[Proposition~5.3]{SS16}}]\label{lem:chang}
Let $B=\Bohr(\Gamma,\rho)$ be a regular Bohr set of rank $d$, let $X\subseteq B$ be nonempty, and let $\eta,\nu\in(0,1]$.
There are a set $\Lambda\subseteq\widehat G$ and a radius $\rho'>0$ with
\[
|\Lambda|\ll\eta^{-2}\log(2|B|/|X|),\qquad \rho'\gg\frac{\rho\nu\eta^2}{d^2\log(2|B|/|X|)},
\]
such that $|1-\gamma(t)|\le\nu$ for all $\gamma\in\Spec_\eta(\mu_X)$ and all $t\in\Bohr(\Gamma\cup\Lambda,\rho')$.
\end{lemma}

\begin{corollary}\label{cor:chang}
Let $B$ be a regular Bohr set of rank $d$ and radius $\rho$, let $X\subseteq B$ be nonempty, let $D=\log(2|B|/|X|)$, and let
$\nu\in(0,1]$. There is a regular Bohr set $T\subseteq B$ with
\[
\rk T\le d+CD,\qquad \frac{c\rho\nu}{d^2D}\le\rad T\le\rho,
\]
such that $|1-\gamma(t)|\le\nu$ for all $\gamma\in\Spec_{1/2}(\mu_X)$ and all $t\in T$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:chang} with $\eta=1/2$, replace $\rho'$ by $\min(\rho',\rho)$, and use Lemma~\ref{lem:bohr}(iii) to pass
to a regular dilate $T$ of $\Bohr(\Gamma\cup\Lambda,\min(\rho',\rho))$. Then $T\subseteq\Bohr(\Gamma,\rho)=B$.
\end{proof}

\subsection{Probabilistic tools}

\begin{lemma}\label{lem:prob}
The following standard facts hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Hoeffding's lemma~\cite{Hoe63})} If $\xi$ is a random variable with $\E\xi=0$ and $a\le\xi\le b$, then
$\E e^{s\xi}\le e^{s^2(b-a)^2/8}$ for every $s\in\R$.
\item \textup{(Khintchine's inequality; see~\cite{Haa81})} If $\epsilon_1,\dots,\epsilon_m$ are independent uniform random
signs and $c_1,\dots,c_m\in\R$, then $\|\sum_j\epsilon_jc_j\|_{L^q}\le\sqrt q\,(\sum_jc_j^2)^{1/2}$ for every $q\ge2$.
\item \textup{(Symmetrization; see~\cite{LT91})} If $\xi_1,\dots,\xi_m$ are independent real random variables with mean zero,
and $\epsilon_1,\dots,\epsilon_m$ are independent random signs, independent of the $\xi_j$, then
$\|\sum_j\xi_j\|_{L^q}\le2\|\sum_j\epsilon_j\xi_j\|_{L^q}$ for every $q\ge1$.
\item If $\xi$ is a bounded random variable with $\E\xi=0$ and $\|\xi\|_{L^q}\le Aq$ for every integer $q\ge2$, then
$\E e^{\lambda\xi}\le1+2(eA\lambda)^2$ for $0\le\lambda\le1/(2eA)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Only (iv) needs proof. Expanding the exponential and using $q!\ge(q/e)^q$,
\[
\E e^{\lambda\xi}=1+\sum_{q\ge2}\frac{\lambda^q\E\xi^q}{q!}\le1+\sum_{q\ge2}\frac{(\lambda Aq)^q}{(q/e)^q}
=1+\sum_{q\ge2}(eA\lambda)^q\le1+2(eA\lambda)^2.\qedhere
\]
\end{proof}

\section{Almost-periodicity from shift-equivariant estimators}\label{sec:framework}

In this section we present the framework of Hosseini, Kelley and Lovett~\cite{HKL26} in the local form needed later. The
only ingredient that depends on the number of summands is the construction of an estimator
(Definition~\ref{def:estimator}). The argument has three steps. First, $\sigma$ is replaced by an exponential model
$\pi\propto e^{\lambda h}$, which cannot be distinguished from $\sigma$ by the relevant tests (Lemma~\ref{lem:expapprox}).
Second, the function $h$ has the form $\E f(x+y_1+\dots+y_b)$, so it admits a shift-equivariant estimator built from a few
samples, and the Croot--Sisask counting argument shows that $e^{\lambda h/2}$ is almost invariant in $L^2$ under many
shifts. Third, Chang's lemma converts these shifts into a Bohr set. Working with $e^{\lambda h/2}$ in $L^2$, rather than
with $h$ itself, is what makes the cost depend on $\sigma$ only through $v$.

\begin{setting}\label{set:main}
Let $S\subseteq G$ be a regular Bohr set of rank $d$ and radius $r$, let $b\ge1$ be an integer, let
$P_1,\dots,P_b\subseteq G$ be nonempty, let $L\subseteq G$, and let $\sigma$ be a probability measure on $G$. Let
$W\subseteq G$ be a set such that
\begin{equation}\label{eq:W}
\supp\sigma\subseteq W\qquad\text{and}\qquad t-(L+P_1+\dots+P_b)\subseteq W\quad\text{for every }t\in S.
\end{equation}
Throughout, $y_1,\dots,y_b$ denote independent random elements of $G$ with $y_i$ uniform on $P_i$. For $t\in G$ let
\[
h_t(x)=\E\,\one_L(t-x-y_1-\dots-y_b)\quad(x\in G),\qquad
F(t)=\ip\sigma{h_t}=(\sigma*\mu_{P_1}*\dots*\mu_{P_b}*\one_L)(t),
\]
and put $v=\log(2|W|\,\|\sigma\|_\infty)$.
\end{setting}

Note that $0\le h_t\le1$, that $h_t(x)=h_0(x-t)$, and that $h_t$ is supported on $t-(L+P_1+\dots+P_b)$, which lies in $W$
when $t\in S$. Since $\sigma$ is supported on $W$, we have $\|\sigma\|_\infty\ge1/|W|$, and so $v\ge\log2$. If
$\sigma=\mu_X$ with $X\subseteq W$, then $v=\log(2|W|/|X|)$; thus $v$ measures the sparsity of $\sigma$ inside $W$.

Let $\cH$ denote the convex hull of $\{\pm h_t:t\in S\}$, a compact convex set of functions on $G$. If
$h=\sum_{t\in S}c_th_t$ with $\sum_t|c_t|\le1$, then
\begin{equation}\label{eq:hf}
h(x)=h_f(x):=\E f(x+y_1+\dots+y_b),\qquad\text{where }f(z)=\sum_{t\in S}c_t\one_L(t-z)\in[-1,1].
\end{equation}
In particular every $h\in\cH$ has the form $h_f$ with $f\colon G\to[-1,1]$, and vanishes outside $W$.

\begin{lemma}[Exponential approximation]\label{lem:expapprox}
Assume Setting~\ref{set:main} and let $\lambda>0$. There is $h\in\cH$ such that, with $Z=|W|+\sum_{x\in W}e^{\lambda h(x)}$,
\[
\Bigl|F(t)-\frac1Z\sum_{x\in W}e^{\lambda h(x)}h_t(x)\Bigr|\le\frac v\lambda\qquad\text{for every }t\in S.
\]
\end{lemma}

This is a localized form of~\cite[Lemma~8]{HKL26}, which the authors describe as a variant of an exponential approximation
argument of Lee. The summand $|W|$ in $Z$ comes from a disjoint copy of $W$ on which all the functions vanish. It ensures
that $Z\ge|W|$, which is used in Lemma~\ref{lem:smooth} to control $e^{\lambda h/2}-1$ where $h$ is negative.

\begin{proof}
Let $W'$ be a disjoint copy of $W$ and $\Omega=W\sqcup W'$. We regard $\sigma$ and all functions in $\cH$ as functions on
$\Omega$ that vanish on $W'$; this is consistent, as they vanish on $G\setminus W$. For $h\in\cH$ let
\[
Z(h)=\sum_{\omega\in\Omega}e^{\lambda h(\omega)}=|W|+\sum_{x\in W}e^{\lambda h(x)},\qquad \Phi(h)=\log Z(h)-\lambda\ip\sigma h.
\]
The function $\Phi$ is continuous and convex on the compact convex set $\cH$; let $h$ be a minimizer, $Z=Z(h)$, and let
$\pi=e^{\lambda h}/Z$, an everywhere positive probability measure on $\Omega$. For $g\in\cH$ and $s\in(0,1]$ we have
$h+s(g-h)\in\cH$, and differentiating $\Phi(h+s(g-h))$ at $s=0^+$ gives $\lambda\ip{\pi-\sigma}{g-h}\ge0$, that is,
\begin{equation}\label{eq:firstorder}
\ip{\sigma-\pi}g\le\ip{\sigma-\pi}h\qquad\text{for all }g\in\cH.
\end{equation}
Let $U$ be the uniform probability measure on $\Omega$, and let $D(\rho\Vert\rho')=\sum_\omega\rho(\omega)\log(\rho(\omega)/\rho'(\omega))\ge0$
denote the Kullback--Leibler divergence. Since $\log(\pi/U)=\lambda h-\log(Z/2|W|)$ on $\Omega$,
\[
D(\sigma\Vert U)-D(\sigma\Vert\pi)=\lambda\ip\sigma h-\log\frac Z{2|W|},\qquad D(\pi\Vert U)=\lambda\ip\pi h-\log\frac Z{2|W|},
\]
and therefore
\[
\lambda\ip{\sigma-\pi}h=D(\sigma\Vert U)-D(\sigma\Vert\pi)-D(\pi\Vert U)\le D(\sigma\Vert U)
=\sum_{x\in W}\sigma(x)\log\bigl(2|W|\sigma(x)\bigr)\le v.
\]
Applying~\eqref{eq:firstorder} with $g=\pm h_t$ gives $|\ip{\sigma-\pi}{h_t}|\le v/\lambda$ for $t\in S$. Finally,
$\ip\sigma{h_t}=F(t)$ and $\ip\pi{h_t}=Z^{-1}\sum_{x\in W}e^{\lambda h(x)}h_t(x)$.
\end{proof}

\begin{lemma}\label{lem:smooth}
Assume Setting~\ref{set:main}, let $h\in\cH$ and $\lambda>0$, put $Z=|W|+\sum_{x\in W}e^{\lambda h(x)}$, and let
$g=e^{\lambda h/2}-1$, a function on $G$ vanishing outside $W$. Then $\|g\|_2^2\le Z$, and for every $t\in S$
\[
\Bigl|\frac1Z\sum_{x\in W}e^{\lambda h(x)}\bigl(h_t(x)-h_0(x)\bigr)\Bigr|\le\frac2{\sqrt Z}\,\|\tau_tg-g\|_2.
\]
\end{lemma}

\begin{proof}
Since $(e^{\lambda h/2}-1)^2\le e^{\lambda h}+1$, we have $\|g\|_2^2\le\sum_{x\in W}(e^{\lambda h(x)}+1)=Z$. Next, since
$h_t(x)=h_0(x-t)$, the substitution $x=y+t$ shows that the left-hand side equals
$Z^{-1}\bigl|\sum_yh_0(y)(e^{\lambda h(y+t)}-e^{\lambda h(y)})\bigr|$, where $y$ ranges over $\supp h_0\subseteq W$; for such
$y$ also $y+t\in\supp h_t\subseteq W$. On $W$ we have $e^{\lambda h}=(1+g)^2$, so
\[
\bigl|e^{\lambda h(y+t)}-e^{\lambda h(y)}\bigr|=|g(y+t)-g(y)|\cdot|2+g(y+t)+g(y)|.
\]
As $0\le h_0\le1$, the Cauchy--Schwarz inequality bounds the left-hand side by
\[
\frac1Z\,\|\tau_tg-g\|_2\Bigl(\sum_{y\in\supp h_0}\bigl(|1+g(y+t)|+|1+g(y)|\bigr)^2\Bigr)^{1/2}.
\]
Since $\sum_{z\in W}(1+g(z))^2=\sum_{z\in W}e^{\lambda h(z)}\le Z$, the last sum is at most $2Z+2Z=4Z$.
\end{proof}

\begin{definition}[Shift-equivariant estimators]\label{def:estimator}
In Setting~\ref{set:main}, let $f\colon G\to[-1,1]$ and let $h_f$ be as in~\eqref{eq:hf}. Let $n,w_{\max}\ge1$ be integers,
$\lambda>0$ and $\delta\in(0,1]$. An \emph{estimator for $h_f$ with $n$ samples, weights bounded by $w_{\max}$, and precision
$(\lambda,\delta)$} consists of indices $i(1),\dots,i(n)\in\{1,\dots,b\}$, integer \emph{weights} $w_1,\dots,w_n$ with
$|w_j|\le w_{\max}$, and a map $\omega\mapsto\widetilde h_\omega$ from $G^n$ to the real functions on $G$, with the following
properties, where $\Omega_0=P_{i(1)}\times\dots\times P_{i(n)}$.
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item \emph{(Support.)} For $\omega\in\Omega_0$ and $x\in G$, $\widetilde h_\omega(x)$ is a linear combination of the
numbers $f(x+z_1+\dots+z_b)$ with $z_i\in P_i$.
\item \emph{(Shift-equivariance.)} For all $\omega\in G^n$ and $s\in G$ we have $\widetilde h_{\omega+s\bw}=\tau_s\widetilde h_\omega$,
where $\omega+s\bw=(\omega_1+w_1s,\dots,\omega_n+w_ns)$.
\item \emph{(Precision.)} If $\omega$ is uniformly distributed on $\Omega_0$, then for every $x\in G$
\[
\E\widetilde h_\omega(x)=h_f(x)\qquad\text{and}\qquad\E\exp\bigl(\lambda(\widetilde h_\omega(x)-h_f(x))\bigr)\le1+\delta^2.
\]
\end{enumerate}
\end{definition}

One should think of $\omega$ as a list of $n$ independent samples, the $j$-th one drawn from $P_{i(j)}$ and carrying the
weight $w_j$. Property (E2) says that moving the $j$-th sample by $w_js$, for every $j$, translates the estimator by $s$.

\begin{theorem}\label{thm:transfer}
Assume Setting~\ref{set:main}, let $\eps\in(0,1]$, and put $\lambda=10v/\eps$ and $\delta=\eps/100$. Let $n,w_{\max}\ge1$
be integers and $K\ge1$, and suppose that
\begin{enumerate}[label=\textup{(\alph*)}]
\item for every $f\colon G\to[-1,1]$, the function $h_f$ admits an estimator with at most $n$ samples, weights bounded by
$w_{\max}$, and precision $(\lambda,\delta)$, and
\item $|P_i+w\cdot S|\le K|P_i|$ for every $i\in\{1,\dots,b\}$ and every integer $w$ with $1\le|w|\le w_{\max}$.
\end{enumerate}
Then there is a regular Bohr set $T\subseteq S$ with
\[
\rk T\le d+Cn\log(2K),\qquad \frac{\eps r}{Cd^2n\log(2K)}\le\rad T\le r,
\]
such that $|F(t)-F(0)|\le\eps$ for every $t\in T$.
\end{theorem}

Theorem~\ref{thm:transfer} is a local form of~\cite[Lemma~9]{HKL26}, combined with Sanders' local Chang lemma. The counting
argument in Step~3 below goes back to Croot and Sisask~\cite{CS10}.

\begin{proof}
\emph{Step 1: the exponential model.} Let $h\in\cH$ and $Z$ be given by Lemma~\ref{lem:expapprox}. Since $v/\lambda=\eps/10$,
\begin{equation}\label{eq:step1}
\bigl|F(t)-\ip\pi{h_t}\bigr|\le\eps/10\quad(t\in S),\qquad\text{where }\ \ip\pi\phi:=\frac1Z\sum_{x\in W}e^{\lambda h(x)}\phi(x).
\end{equation}
By~\eqref{eq:hf}, $h=h_f$ for some $f\colon G\to[-1,1]$. Let $g=e^{\lambda h/2}-1$. By~\eqref{eq:step1} and
Lemma~\ref{lem:smooth}, it suffices to find a regular Bohr set $T\subseteq S$ with the stated rank and radius such that
\begin{equation}\label{eq:goal}
\|\tau_tg-g\|_2\le7\delta\sqrt Z\qquad\text{for all }t\in T,
\end{equation}
because then $|F(t)-F(0)|\le\eps/10+14\delta+\eps/10<\eps$ for $t\in T$.

\emph{Step 2: sampling.} Fix an estimator for $h_f$ as in (a). Since $K\ge1$, it does no harm to assume that it uses
exactly $n$ samples (a smaller number only improves the bound in Step~3). For $\omega\in G^n$ let
$g_\omega=e^{\lambda\widetilde h_\omega/2}-1$. Let $\omega\in\Omega_0$ and $x\notin W$. If
$f(x+z_1+\dots+z_b)\ne0$ for some $z_i\in P_i$, then $t-x-z_1-\dots-z_b\in L$ for some $t\in S$ by the definition of $f$,
so $x\in t-(L+P_1+\dots+P_b)\subseteq W$, a contradiction. Hence, by (E1), $\widetilde h_\omega(x)=0$, and $g_\omega$
vanishes outside $W$, as does $g$. For $x\in W$ let $\xi=\lambda(\widetilde h_\omega(x)-h(x))$ with $\omega$ uniform on
$\Omega_0$. By (E3) and Jensen's inequality ($\E e^{\xi/2}\ge e^{\E\xi/2}=1$),
\[
\E\bigl(e^{\xi/2}-1\bigr)^2=\E e^{\xi}-2\E e^{\xi/2}+1\le\delta^2.
\]
Since $g_\omega(x)-g(x)=e^{\lambda h(x)/2}(e^{\xi/2}-1)$, summing over $x\in W$ gives
\[
\E\|g_\omega-g\|_2^2\le\delta^2\sum_{x\in W}e^{\lambda h(x)}\le\delta^2Z.
\]
By Markov's inequality, the set $\Omega_{\rm good}$ of those $\omega\in\Omega_0$ with $\|g_\omega-g\|_2\le2\delta\sqrt Z$
satisfies $|\Omega_{\rm good}|\ge\frac34|\Omega_0|$.

\emph{Step 3: counting.} Consider the map $(\omega,s)\mapsto\omega+s\bw$ on $\Omega_{\rm good}\times S$. Its image lies in
$\prod_{j}(P_{i(j)}+w_j\cdot S)$, which by (b) has at most $K^n|\Omega_0|$ elements. Hence some $\omega^*$ has at least
$\frac34K^{-n}|S|$ preimages. Distinct preimages of $\omega^*$ have distinct second coordinates, so the set
\[
X=\{s\in S:\ \omega^*-s\bw\in\Omega_{\rm good}\}
\]
has at least $\frac34K^{-n}|S|$ elements. For $s\in X$ let $\omega_s=\omega^*-s\bw$. By (E2),
$\tau_s\widetilde h_{\omega_s}=\widetilde h_{\omega^*}$, and hence $\tau_sg_{\omega_s}=g_{\omega^*}$, for every $s\in X$.
Consequently, for $s,s'\in X$,
\[
\|\tau_sg-\tau_{s'}g\|_2\le\|\tau_s(g-g_{\omega_s})\|_2+\|\tau_{s'}(g_{\omega_{s'}}-g)\|_2\le4\delta\sqrt Z,
\]
that is, $\|\tau_{s-s'}g-g\|_2\le4\delta\sqrt Z$.

\emph{Step 4: Fourier analysis.} Square the last inequality and average over $s,s'\in X$. By Parseval's identity, and since
$\E_{s,s'\in X}|\gamma(s-s')-1|^2=2-2|\widehat{\mu_X}(\gamma)|^2$,
\[
\frac1{|G|}\sum_{\gamma\in\widehat G}|\widehat g(\gamma)|^2\bigl(2-2|\widehat{\mu_X}(\gamma)|^2\bigr)\le16\delta^2Z.
\]
For $\gamma\notin\Spec_{1/2}(\mu_X)$ the factor in brackets is at least $3/2$, and therefore
\begin{equation}\label{eq:offspec}
\frac1{|G|}\sum_{\gamma\notin\Spec_{1/2}(\mu_X)}|\widehat g(\gamma)|^2\le11\delta^2Z.
\end{equation}

\emph{Step 5: the Bohr set.} We have $D:=\log(2|S|/|X|)\le n\log K+\log(8/3)\le3n\log(2K)$. Corollary~\ref{cor:chang}
applied to $X\subseteq S$ with $\nu=\delta$ gives a regular Bohr set $T\subseteq S$ with $\rk T\le d+Cn\log(2K)$ and
$c\eps r/(d^2n\log(2K))\le\rad T\le r$, such that $|1-\gamma(t)|\le\delta$ for all $\gamma\in\Spec_{1/2}(\mu_X)$ and
$t\in T$. For such $t$, by Parseval's identity, Lemma~\ref{lem:smooth} and~\eqref{eq:offspec},
\[
\|\tau_tg-g\|_2^2=\frac1{|G|}\sum_\gamma|\widehat g(\gamma)|^2|\gamma(t)-1|^2\le\delta^2\|g\|_2^2+4\cdot11\delta^2Z\le45\delta^2Z,
\]
which proves~\eqref{eq:goal}.
\end{proof}

For one sampled summand, an estimator is given by the empirical average.

\begin{lemma}\label{lem:hoeffding}
In Setting~\ref{set:main} with $b=1$, let $\lambda>0$ and $\delta\in(0,1]$. For every $f\colon G\to[-1,1]$, the function
$h_f$ admits an estimator with $n=\lceil\lambda^2/\delta^2\rceil$ samples, all of weight $1$, and precision
$(\lambda,\delta)$.
\end{lemma}

\begin{proof}
Let $\widetilde h_\omega(x)=n^{-1}\sum_{j=1}^nf(x+\omega_j)$. Properties (E1) and (E2) are clear, and
$\E\widetilde h_\omega(x)=h_f(x)$. The variables $f(x+\omega_j)-h_f(x)$ are independent, have mean zero and take values in
an interval of length $2$, so by Lemma~\ref{lem:prob}(i)
\[
\E\exp\bigl(\lambda(\widetilde h_\omega(x)-h_f(x))\bigr)\le\exp\bigl(n\cdot(\lambda/n)^2\cdot4/8\bigr)=e^{\lambda^2/(2n)}\le e^{\delta^2/2}\le1+\delta^2.\qedhere
\]
\end{proof}

\begin{corollary}[Twofold almost-periodicity, local form]\label{cor:twofold}
Assume Setting~\ref{set:main} with $b=1$, let $\eps\in(0,1]$, and suppose that $|P_1+S|\le K|P_1|$. Then there is a regular
Bohr set $T\subseteq S$ with
\[
\rk T\le d+C\eps^{-4}v^2\log(2K),\qquad \frac{\eps^5r}{Cd^2v^2\log(2K)}\le\rad T\le r,
\]
such that $|F(t)-F(0)|\le\eps$ for every $t\in T$.
\end{corollary}

\begin{proof}
With $\lambda=10v/\eps$ and $\delta=\eps/100$, Lemma~\ref{lem:hoeffding} provides estimators with
$n=\lceil(10^3v/\eps^2)^2\rceil\le2\cdot10^6v^2/\eps^4$ samples of weight $1$. Hypothesis (b) of
Theorem~\ref{thm:transfer} with $w_{\max}=1$ holds because $(-1)\cdot S=S$. Apply Theorem~\ref{thm:transfer}.
\end{proof}

In the symmetric global case ($\sigma=\mu_A$, $P_1=A$, $S=W=G$), Corollary~\ref{cor:twofold} gives rank
$O(\eps^{-4}\log^3(2/\alpha))$, as in~\cite[Theorem~2]{HKL26}. An asymmetric dependence of the same kind, linear in one
sparsity parameter and quadratic in the other, appears in~\cite[Theorem~1.8]{Fei26}. We have included the short deduction
because the local form is what is needed in Section~\ref{sec:equations}.

\section{The integer-weight estimator}\label{sec:estimator}

In this section $b=3$. Fix $f\colon G\to[-1,1]$, write $\mu_i=\mu_{P_i}$, and for signed measures $\xi_1,\xi_2,\xi_3$ on $G$
let
\[
\cF(\xi_1,\xi_2,\xi_3)(x)=\sum_{y_1,y_2,y_3}f(x+y_1+y_2+y_3)\,\xi_1(y_1)\xi_2(y_2)\xi_3(y_3).
\]
Then $\cF$ is trilinear, $|\cF(\xi_1,\xi_2,\xi_3)(x)|\le\|\xi_1\|_1\|\xi_2\|_1\|\xi_3\|_1$, and $h_f=\cF(\mu_1,\mu_2,\mu_3)$.
For $i\in\{1,2,3\}$ and a signed measure $\xi$ we write $\cF^{(i)}(\xi)$ for $\cF$ evaluated with $\xi$ in the $i$-th slot and
$\mu_{i'}$ in the other slots $i'\ne i$.

\subsection{A bilinear moment bound}\label{sec:bilinear}

\begin{lemma}\label{lem:bilinear}
Let $\mu,\mu'$ be probability measures on $G$, let $Y_1,\dots,Y_m,Z_1,\dots,Z_{m'}$ be independent random elements of $G$
with $Y_a\sim\mu$ and $Z_{a'}\sim\mu'$, and let $\nu=\frac1m\sum_a\delta_{Y_a}$ and $\nu'=\frac1{m'}\sum_{a'}\delta_{Z_{a'}}$.
Let $\cK\colon G\times G\to[-1,1]$ be a random function independent of $(Y_a)$ and $(Z_{a'})$. Then for every $q\ge2$
\[
\Bigl\|\sum_{y,z}\cK(y,z)\,(\nu-\mu)(y)\,(\nu'-\mu')(z)\Bigr\|_{L^q}\le\frac{16q}{\sqrt{mm'}}.
\]
\end{lemma}

This is an $L^q$ analogue of~\cite[Lemma~10]{HKL26}.

\begin{proof}
Conditioning on $\cK$, we may assume that $\cK$ is deterministic. Let
\[
\overline\cK(y,z)=\cK(y,z)-\sum_{y'}\mu(y')\cK(y',z)-\sum_{z'}\mu'(z')\cK(y,z')+\sum_{y',z'}\mu(y')\mu'(z')\cK(y',z').
\]
Then $|\overline\cK|\le4$, $\sum_y\mu(y)\overline\cK(y,z)=0$ for every $z$, $\sum_z\mu'(z)\overline\cK(y,z)=0$ for every $y$,
and expanding the definitions of $\nu$ and $\nu'$ shows that
\[
\Phi:=\sum_{y,z}\cK(y,z)(\nu-\mu)(y)(\nu'-\mu')(z)=\frac1{mm'}\sum_{a,a'}\overline\cK(Y_a,Z_{a'}).
\]
Let $(\epsilon_a)$ and $(\epsilon'_{a'})$ be independent uniform random signs, independent of everything else, and let
\[
\Phi_1=\frac1{mm'}\sum_{a,a'}\epsilon_a\overline\cK(Y_a,Z_{a'}),\qquad
\Phi_2=\frac1{mm'}\sum_{a,a'}\epsilon_a\epsilon'_{a'}\overline\cK(Y_a,Z_{a'}).
\]
Conditionally on $(Z_{a'})$, the variables $\sum_{a'}\overline\cK(Y_a,Z_{a'})$, $1\le a\le m$, are independent with mean zero.
Hence $\|\Phi\|_{L^q}\le2\|\Phi_1\|_{L^q}$ by Lemma~\ref{lem:prob}(iii). Conditionally on $(Y_a)$ and $(\epsilon_a)$, the
variables $X_{a'}:=\sum_a\epsilon_a\overline\cK(Y_a,Z_{a'})$, $1\le a'\le m'$, are independent with mean zero, so in the
same way $\|\Phi_1\|_{L^q}\le2\|\Phi_2\|_{L^q}$. We now apply Lemma~\ref{lem:prob}(ii) to the signs $\epsilon'_{a'}$,
conditionally on everything else, then Minkowski's inequality in $L^{q/2}$, and then Lemma~\ref{lem:prob}(ii) to the signs
$\epsilon_a$, conditionally on $(Y_a)$ and $(Z_{a'})$; the last step gives $\|X_{a'}\|_{L^q}\le\sqrt q\,(16m)^{1/2}$. Hence
\[
\|\Phi_2\|_{L^q}\le\frac{\sqrt q}{mm'}\Bigl\|\Bigl(\sum_{a'}X_{a'}^2\Bigr)^{1/2}\Bigr\|_{L^q}
\le\frac{\sqrt q}{mm'}\Bigl(\sum_{a'}\|X_{a'}\|_{L^q}^2\Bigr)^{1/2}\le\frac{\sqrt q}{mm'}\bigl(m'\cdot16qm\bigr)^{1/2}=\frac{4q}{\sqrt{mm'}}.
\]
Hence $\|\Phi\|_{L^q}\le16q/\sqrt{mm'}$.
\end{proof}

\subsection{Construction of the estimator}\label{sec:estimator-construction}

Let $M\ge2$ be an integer and $J=\lceil\log_2M\rceil$, so that $M\le2^J<2M$. Let
\[
\cW=\{2^j:0\le j\le J\}\cup\{1-2^j:1\le j\le J\},\qquad m_w=\bigl\lceil M|w|^{-1/2}\bigr\rceil\quad(w\in\cW).
\]
For each pair $(i,w)\in\{1,2,3\}\times\cW$, called a \emph{batch}, we take $m_w$ samples, all of which carry the weight $w$,
and we denote their empirical measure by $\nu_{i,w}$. When the samples are independent and those of batch $(i,w)$ are uniform
on $P_i$, we write $\Delta_{i,w}=\nu_{i,w}-\mu_i$.

For $r\in\{1,2,3\}$ let $I_r$ be the set of injective maps $\iota\colon\{1,\dots,r\}\to\{1,2,3\}$. For a list
$(w_1,\dots,w_r)\in\cW^r$ let
\[
\Psi(w_1,\dots,w_r)=\frac1{|I_r|}\sum_{\iota\in I_r}\cF(\xi^\iota_1,\xi^\iota_2,\xi^\iota_3),\qquad
\xi^\iota_i=\begin{cases}\nu_{i,w_q}&\text{if }i=\iota(q),\\ \mu_i&\text{if }i\notin\iota(\{1,\dots,r\}).\end{cases}
\]
In words, the $r$ listed weights are placed in $r$ distinct slots in all possible ways; slot $i$ receives the batch $(i,w)$ of
the weight $w$ placed there, and the remaining slots receive the exact measures. We define
\begin{equation}\label{eq:estimator}
\widetilde h=\Psi(1)+\sum_{j=0}^{J-1}2^{-j-1}\Bigl[\Psi\bigl(2^{j+1},\,1-2^{j+1}\bigr)-\Psi\bigl(2^j,\,2^j,\,1-2^{j+1}\bigr)\Bigr].
\end{equation}
Each batch $(i,w)$ is used in every term in which the weight $w$ is placed in slot $i$. This reuse is essential.

\begin{lemma}\label{lem:estimator}
Let $M\ge2$ and $f\colon G\to[-1,1]$. Regard $\widetilde h$ in~\eqref{eq:estimator} as a function of its
$n=3\sum_{w\in\cW}m_w$ samples. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $n\le30M$, and every weight $w$ satisfies $|w|<2M$;
\item $\widetilde h$ satisfies (E1) and (E2);
\item if all samples are independent, those of batch $(i,w)$ being uniform on $P_i$, then for every $x\in G$ we have
$\E\widetilde h(x)=h_f(x)$ and
\[
\bigl\|\widetilde h(x)-h_f(x)\bigr\|_{L^q}\le\frac{C_1q}M\qquad\text{for every }q\ge2,
\]
where $C_1=401$;
\item consequently, $\widetilde h$ is an estimator for $h_f$ with at most $30M$ samples, weights bounded by $2M$, and
precision $(\lambda,\delta)$, whenever $\lambda>0$, $\delta\in(0,1]$ and $M\ge2eC_1\lambda/\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have $\sum_{j=0}^J2^{-j/2}\le(1-2^{-1/2})^{-1}\le3.42$. For $1\le j\le J$ we have $|1-2^j|=2^j-1\ge2^{j-1}$, so
$\sum_{j=1}^J(2^j-1)^{-1/2}\le3.42$ as well. Since $|\cW|=2J+1$ and $J\le\log_2M+1\le M$,
\[
n\le3\sum_{w\in\cW}\bigl(M|w|^{-1/2}+1\bigr)\le3\,(6.84M+2J+1)\le30M.
\]
Every weight has absolute value at most $2^J<2M$.

(ii) Each term of~\eqref{eq:estimator} is a linear combination of values $f(x+z_1+z_2+z_3)$ with $z_i$ in the support of the
measure in slot $i$. That support lies in $P_i$ when the samples of the batches $(i,\cdot)$ lie in $P_i$, which proves (E1).
For (E2), suppose that every sample of batch $(i,w)$ is moved by $ws$. Then $\nu_{i,w}$ is replaced by its translate by
$ws$. In a term $\cF(\xi^\iota_1,\xi^\iota_2,\xi^\iota_3)$ of $\Psi(w_1,\dots,w_r)$, substitute $z_i\mapsto z_i+w's$ in
each slot $i$, where $w'$ is the weight placed in that slot ($w'=0$ for exact measures). This shows that the term becomes
$x\mapsto\cF(\xi^\iota_1,\xi^\iota_2,\xi^\iota_3)(x+(w_1+\dots+w_r)s)$. Every list occurring in~\eqref{eq:estimator}, namely
$(1)$, $(2^{j+1},1-2^{j+1})$ and $(2^j,2^j,1-2^{j+1})$, sums to $1$. Hence $\widetilde h$ is translated by $s$.

(iii) \emph{Unbiasedness.} In every term $\cF(\xi^\iota_1,\xi^\iota_2,\xi^\iota_3)$, empirical measures in different slots
come from different batches, so they are independent; and $\E\nu_{i,w}=\mu_i$. By multilinearity every such term has
expectation $\cF(\mu_1,\mu_2,\mu_3)=h_f$. Hence $\E\Psi(w_1,\dots,w_r)(x)=h_f(x)$ for every list, and
$\E\widetilde h(x)=h_f(x)$, because the coefficients in~\eqref{eq:estimator} add up to $1$.

\emph{Expansion.} Fix $x\in G$, and for $w\in\cW$ let $A_w=\frac13\sum_{i=1}^3\cF^{(i)}(\Delta_{i,w})(x)$. Substituting
$\nu_{i,w}=\mu_i+\Delta_{i,w}$ into each term of $\Psi(w_1,\dots,w_r)$ and expanding, we obtain
\[
\Psi(w_1,\dots,w_r)(x)=h_f(x)+\sum_{q=1}^rA_{w_q}+R(w_1,\dots,w_r).
\]
Here $R(w_1,\dots,w_r)$ is the average over $\iota\in I_r$ of the sum of those terms of the expansion that contain $\Delta$'s in
at least two slots. For the first-order terms we used that, for fixed $q$, as $\iota$ runs over $I_r$ the slot $\iota(q)$
takes each of the values $1,2,3$ equally often, so that
$|I_r|^{-1}\sum_\iota\cF^{(\iota(q))}(\Delta_{\iota(q),w_q})(x)=A_{w_q}$.

\emph{Cancellation of the first-order terms.} The first-order part of the $j$-th bracket in~\eqref{eq:estimator} is
\[
\bigl(A_{2^{j+1}}+A_{1-2^{j+1}}\bigr)-\bigl(2A_{2^j}+A_{1-2^{j+1}}\bigr)=A_{2^{j+1}}-2A_{2^j}.
\]
Here it is essential that both terms use the same batches $(i,1-2^{j+1})$, so that the two quantities $A_{1-2^{j+1}}$
coincide. Therefore
\[
\widetilde h(x)-h_f(x)=A_1+\sum_{j=0}^{J-1}\bigl(2^{-j-1}A_{2^{j+1}}-2^{-j}A_{2^j}\bigr)+\cE=2^{-J}A_{2^J}+\cE,
\]
where $\cE=\sum_{j=0}^{J-1}2^{-j-1}\bigl[R(2^{j+1},1-2^{j+1})-R(2^j,2^j,1-2^{j+1})\bigr]$. Since
$|A_w|\le\frac13\sum_i\|\Delta_{i,w}\|_1\le2$, we have $|2^{-J}A_{2^J}|\le2/M$.

\emph{Higher-order terms.} Consider a term of the expansion with $\Delta_{i,w}$ in slot $i$ and $\Delta_{i',w'}$ in slot
$i'\ne i$. It can be written as $\sum_{y,z}\cK(y,z)\Delta_{i,w}(y)\Delta_{i',w'}(z)$, where
$\cK(y,z)=\sum_uf(x+y+z+u)\xi(u)$ and $\xi$ is the measure in the third slot. This measure is either exact or of the form
$\Delta_{i'',w''}$. In either case $\|\xi\|_1\le2$, so $|\cK|\le2$, and $\cK$ is independent of the batches $(i,w)$ and
$(i',w')$. By Lemma~\ref{lem:bilinear} applied to $\cK/2$, the $L^q$ norm of the term is at most
\[
\frac{32q}{\sqrt{m_wm_{w'}}}\le\frac{32q\,(|w||w'|)^{1/4}}M.
\]
In the $j$-th bracket of~\eqref{eq:estimator} all weights have absolute value at most $2^{j+1}$, and
$R(2^{j+1},1-2^{j+1})$ and $R(2^j,2^j,1-2^{j+1})$ are averages of sums of at most one and at most four such terms,
respectively. By Minkowski's inequality,
\[
\|\cE\|_{L^q}\le\sum_{j=0}^{J-1}2^{-j-1}\cdot5\cdot\frac{32q\,2^{(j+1)/2}}M\le\frac{160q}M\sum_{j\ge1}2^{-j/2}\le\frac{400q}M.
\]
Together with the bound for $2^{-J}A_{2^J}$ and $2/M\le q/M$, this proves (iii).

(iv) By (iii) and Lemma~\ref{lem:prob}(iv) with $A=C_1/M$: if $M\ge2eC_1\lambda/\delta$, then $\lambda\le M/(2eC_1)$ and
$\E\exp(\lambda(\widetilde h(x)-h_f(x)))\le1+2(eC_1\lambda/M)^2\le1+\delta^2/2$. Together with (i) and (ii), this shows that
$\widetilde h$ is an estimator with the stated parameters.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:fourfold}}

Let $C_1$ be as in Lemma~\ref{lem:estimator}, let $\lambda=10v/\eps$ and $\delta=\eps/100$, and let $C'=2000eC_1$, so that
$M=\lceil C'v/\eps^2\rceil\ge2eC_1\lambda/\delta$ and $M\ge2$. By Lemma~\ref{lem:estimator}(iv), hypothesis~(a) of
Theorem~\ref{thm:transfer} holds with $n=30M$ and $w_{\max}=2M$. Hypothesis~(b) is the assumption of
Theorem~\ref{thm:fourfold}. Let $C''$ be the constant of Theorem~\ref{thm:transfer}. That theorem gives a regular Bohr set
$T\subseteq S$ with $|F(t)-F(0)|\le\eps$ on $T$, rank at most $d+30C''M\log(2K)$, and radius between
$\eps r/(30C''d^2M\log(2K))$ and $r$. Since $M\le2C'v/\eps^2$, the theorem holds with $C=60C'C''$. \qed

\subsection{Remarks}

\begin{remark}[Why the dyadic chain is needed]\label{rem:obstruction}
Consider any estimator of the following type: a linear combination $\sum_\tau c_\tau\cF(\xi^\tau_1,\xi^\tau_2,\xi^\tau_3)$, in
which each slot carries either an exact measure or the empirical measure of a batch of samples, each batch has an integer
weight, and shift-equivariance holds because the weights of the batches in each term add up to $1$. Unbiasedness forces
$\sum_\tau c_\tau=1$. For a batch $\beta$ of weight $w_\beta$, let $c(\beta)$ be the sum of $c_\tau$ over the terms in which
$\beta$ occurs. This is the coefficient with which the first-order error of $\beta$ appears in the expansion of the estimator.
Then
\[
\sum_\beta w_\beta\,c(\beta)=\sum_\tau c_\tau\sum_{\beta\in\tau}w_\beta=\sum_\tau c_\tau=1,
\]
so the first-order error cannot vanish identically, and $\sum_\beta|c(\beta)|\ge1/w_{\max}$ if all weights are bounded by
$w_{\max}$. In characteristic two the weight sums need only be odd, and the estimator~\eqref{eq:hkl-est}, with all weights
equal to $1$, has $c(\beta)=0$ for every batch. In~\eqref{eq:estimator} the only uncancelled first-order error is that of the
batches of weight $2^J$, which appear with coefficient $2^{-J}/3$ each, so the bound above is attained up to a constant
factor.
\end{remark}

\begin{remark}[The $L^1$ form]\label{rem:L1}
Suppose that $W=G$. Replace $\cH$ by the convex hull $\cH_*$ of all functions $\pm\E\phi(t-x-y_1-\dots-y_b)$ with $t\in S$ and
$\phi\colon G\to[0,1]$. This is a compact convex set whose elements still have the form~\eqref{eq:hf}. With this choice the
proofs of Lemma~\ref{lem:expapprox}, Lemma~\ref{lem:smooth} (using $|h_0|\le1$ and $W=G$) and Theorem~\ref{thm:transfer} go
through verbatim. They show that, under the hypotheses of Theorem~\ref{thm:transfer}, the Bohr set $T$ satisfies
$\sup_\phi|(\Phi*\phi)(t)-(\Phi*\phi)(0)|\le\eps$ for $t\in T$, where $\Phi=\sigma*\mu_{P_1}*\dots*\mu_{P_b}$. Since $\Phi$ and
$\tau_t\Phi$ are probability measures, this is equivalent to $\|\tau_t\Phi-\Phi\|_1\le2\eps$. In the symmetric global case
$S=W=G$, $\sigma=\mu_A$, $P_i=A$, with $\eps$ replaced by $\eps/2$, this gives Theorem~\ref{thm:global} below, for which we
give a direct proof in Section~\ref{sec:global}.
\end{remark}

\section{The global case: a Bogolyubov--Ruzsa lemma for \texorpdfstring{$4A-4A$}{4A-4A}}\label{sec:global}

Throughout this section, $A\subseteq G$ has density $\alpha=|A|/|G|>0$, and $u=\log(2/\alpha)$. We write $\mu=\mu_A$,
$Q=\mu*\mu*\mu$ and $P=\mu*Q$, the fourfold convolution of $\mu_A$ with itself. When $S=W=G$, the argument of
Section~\ref{sec:framework} simplifies considerably: no regularity of Bohr sets is needed, and the exponential model can be
compared with $\mu$ in $L^1$. We present this argument, which follows the proof of~\cite[Theorem~3]{HKL26}, with the
estimator of Section~\ref{sec:estimator} in place of the estimator of~\cite{HKL26}. Of the earlier results we use only
Lemma~\ref{lem:estimator}. It concerns only the sets $P_1,P_2,P_3$ and the function $f$, and we apply it with
$P_1=P_2=P_3=A$.

\begin{theorem}[Global fourfold almost-periodicity]\label{thm:global}
There are absolute constants $C,c>0$ such that for every $\eps\in(0,1]$ there is a Bohr set $B=\Bohr(\Gamma,\rho)$ with
\[
|\Gamma|\le C\eps^{-2}u^2\qquad\text{and}\qquad\rho\ge c\eps^3u^{-2}
\]
such that $\|\tau_tP-P\|_1\le\eps$ for every $t\in B$.
\end{theorem}

Theorem~\ref{thm:global} is the analogue of~\cite[Theorem~3]{HKL26} in arbitrary finite abelian groups. It can also be
deduced from the local $L^1$ form of Theorem~\ref{thm:transfer} described in Remark~\ref{rem:L1}, but the direct proof is
shorter.

\subsection{An exponential approximation}

Let $\cH_0$ be the set of functions
\[
h_f(x)=\sum_yQ(y)f(x+y)=\E f(x+y_1+y_2+y_3)\qquad(x\in G),
\]
where $f\colon G\to[-1,1]$ and $y_1,y_2,y_3$ are independent and uniform on $A$. It is a compact convex set, being the image
of $[-1,1]^G$ under a linear map, and $-h_f=h_{-f}$.

\begin{lemma}\label{lem:globalexp}
Let $\lambda>0$. There is $f\colon G\to[-1,1]$ such that, with $h=h_f$,
\[
\|P-\pi*Q\|_1\le\frac{\log(1/\alpha)}\lambda,\qquad\text{where }\ \pi=\frac{e^{\lambda h}}{\sum_ye^{\lambda h(y)}}.
\]
\end{lemma}

This is the global form of Lemma~\ref{lem:expapprox}; compare~\cite[Lemma~8]{HKL26}. In the global case no auxiliary copy of
$W$ is needed, and all tests $h_\phi$ are handled at once.

\begin{proof}
The function $\Phi(h)=\log\sum_xe^{\lambda h(x)}-\lambda\ip\mu h$ is continuous and convex on $\cH_0$. Let $h=h_f$ be a
minimizer, and define $\pi$ as above. For $g\in\cH_0$ and $s\in(0,1]$ we have $h+s(g-h)\in\cH_0$, and the derivative of
$\Phi(h+s(g-h))$ at $s=0^+$ is $\lambda\ip{\pi-\mu}{g-h}\ge0$. Thus $\ip{\mu-\pi}g\le\ip{\mu-\pi}h$ for every $g\in\cH_0$. For
$\phi\colon G\to[-1,1]$, the substitution $z=x+y$ gives
\[
\ip{\mu-\pi}{h_\phi}=\sum_x(\mu-\pi)(x)\sum_yQ(y)\phi(x+y)=\sum_z\phi(z)\bigl((\mu-\pi)*Q\bigr)(z).
\]
Since $(\mu-\pi)*Q=P-\pi*Q$, choosing for $\phi$ the sign of $P-\pi*Q$ shows that $\|P-\pi*Q\|_1\le\ip{\mu-\pi}h$. By
Jensen's inequality applied to the average over $A$,
\[
\log\Bigl(\frac1{|G|}\sum_xe^{\lambda h(x)}\Bigr)\ge\log\Bigl(\alpha\,\E_{x\in A}e^{\lambda h(x)}\Bigr)\ge\log\alpha+\lambda\ip\mu h.
\]
On the other hand, since $\log(|G|\pi)=\lambda h-\log\bigl(|G|^{-1}\sum_ye^{\lambda h(y)}\bigr)$,
\[
0\le\sum_x\pi(x)\log\bigl(|G|\pi(x)\bigr)=\lambda\ip\pi h-\log\Bigl(\frac1{|G|}\sum_ye^{\lambda h(y)}\Bigr).
\]
Combining the two displays gives $\lambda\ip{\mu-\pi}h\le\log(1/\alpha)$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:global}}

Let $\lambda=10u/\eps$ and $\delta=\eps/100$. Let $f$, $h=h_f$ and $\pi$ be given by Lemma~\ref{lem:globalexp}, so that
$\|P-\pi*Q\|_1\le\eps/10$, and let $g=\sqrt\pi$, so that $\|g\|_2=1$. For $t\in G$ we have $\tau_t(\pi*Q)=(\tau_t\pi)*Q$, and
convolution with $Q$ does not increase the $L^1$ norm. Moreover $\tau_t\pi-\pi=(\tau_tg-g)(\tau_tg+g)$ and
$\|\tau_tg+g\|_2\le2$. By the Cauchy--Schwarz inequality,
\[
\|\tau_tP-P\|_1\le2\|P-\pi*Q\|_1+\|\tau_t\pi-\pi\|_1\le\frac\eps5+2\|\tau_tg-g\|_2.
\]
It therefore suffices to find a Bohr set $B$ of the stated rank and radius such that
\begin{equation}\label{eq:globalgoal}
\|\tau_tg-g\|_2\le7\delta\qquad\text{for all }t\in B,
\end{equation}
because then $\|\tau_tP-P\|_1\le\eps/5+14\delta<\eps$ for $t\in B$.

\emph{Sampling.} Let $C_1$ be the constant of Lemma~\ref{lem:estimator}, let $M=\lceil2eC_1\lambda/\delta\rceil$, and let
$\widetilde h_\omega$ be the estimator~\eqref{eq:estimator} for $h_f$, with $P_1=P_2=P_3=A$. By Lemma~\ref{lem:estimator},
it is a function of $n\le30M$ samples $\omega\in G^n$, which carry integer weights $\bw=(w_1,\dots,w_n)$, and it has the
following two properties. First, $\widetilde h_{\omega+s\bw}=\tau_s\widetilde h_\omega$ for all $\omega\in G^n$ and $s\in G$.
Second, if $\omega$ is uniform on $A^n$, then for every $x\in G$ the random variable
$\xi_x=\lambda(\widetilde h_\omega(x)-h(x))$ satisfies $\E\xi_x=0$ and $\E e^{\xi_x}\le1+\delta^2$. Let
$g_\omega=e^{\lambda\widetilde h_\omega/2}/(\sum_ye^{\lambda h(y)})^{1/2}$, so that $g_\omega(x)-g(x)=g(x)(e^{\xi_x/2}-1)$.
Since $\E e^{\xi_x/2}\ge e^{\E\xi_x/2}=1$ by Jensen's inequality,
\[
\E\|g_\omega-g\|_2^2=\sum_xg(x)^2\bigl(\E e^{\xi_x}-2\E e^{\xi_x/2}+1\bigr)\le\delta^2\|g\|_2^2=\delta^2.
\]
By Markov's inequality, the set $\Omega_{\rm good}$ of those $\omega\in A^n$ with $\|g_\omega-g\|_2\le2\delta$ has at least
$\frac34|A|^n$ elements.

\emph{Counting.} The map $(\omega,s)\mapsto\omega+s\bw$ sends $\Omega_{\rm good}\times G$ into $G^n$. Hence some
$\omega^*\in G^n$ has at least $\frac34|A|^n|G|/|G|^n=\frac34\alpha^n|G|$ preimages, and distinct preimages have distinct
second coordinates. Thus $X=\{s\in G:\omega^*-s\bw\in\Omega_{\rm good}\}$ has at least $\frac34\alpha^n|G|$ elements. For
$s\in X$ let $\omega_s=\omega^*-s\bw$. Then $\tau_sg_{\omega_s}=g_{\omega^*}$, and so, for $s,s'\in X$,
\[
\|\tau_{s-s'}g-g\|_2=\|\tau_sg-\tau_{s'}g\|_2\le\|\tau_s(g-g_{\omega_s})\|_2+\|\tau_{s'}(g_{\omega_{s'}}-g)\|_2\le4\delta.
\]

\emph{Fourier analysis.} By Parseval's identity, and since $\E_{s,s'\in X}|\gamma(s-s')-1|^2=2-2|\widehat{\mu_X}(\gamma)|^2$,
the average of $\|\tau_{s-s'}g-g\|_2^2$ over $s,s'\in X$ equals
$|G|^{-1}\sum_\gamma|\widehat g(\gamma)|^2(2-2|\widehat{\mu_X}(\gamma)|^2)$, which is therefore at most $16\delta^2$. For
$\gamma\notin\Spec_{1/2}(\mu_X)$ the factor $2-2|\widehat{\mu_X}(\gamma)|^2$ exceeds $3/2$, and hence
\begin{equation}\label{eq:globaloff}
\frac1{|G|}\sum_{\gamma\notin\Spec_{1/2}(\mu_X)}|\widehat g(\gamma)|^2\le11\delta^2.
\end{equation}

\emph{Chang's lemma.} We now use Chang's argument~\cite{Cha02}. A set $\Lambda\subseteq\widehat G$ is \emph{dissociated} if
$\prod_{\chi\in\Lambda}\chi^{e_\chi}$ is nontrivial for every nonzero $(e_\chi)\in\{-1,0,1\}^\Lambda$. Let $\Lambda$ be a
maximal dissociated subset of $\Spec_{1/2}(\mu_X)$. By maximality, every $\gamma\in\Spec_{1/2}(\mu_X)$ can be written as
$\gamma=\prod_{\chi\in\Lambda}\chi^{e_\chi}$ with $e_\chi\in\{-1,0,1\}$. For $\chi\in\Lambda$ choose $c_\chi\in\CC$ with
$|c_\chi|=1$ and $c_\chi\E_{s\in X}\chi(s)=|\widehat{\mu_X}(\chi)|\ge1/2$, put $\theta_\chi=\frac14\operatorname{Re}(c_\chi\chi)$,
and let $\varphi=\prod_{\chi\in\Lambda}(1+\theta_\chi)$. Then $\varphi\ge0$, and expanding the product and using that
$\Lambda$ is dissociated, we get $\sum_{x\in G}\varphi(x)=|G|$. On the other hand, $|\theta_\chi|\le\frac14$,
$\E_{s\in X}\theta_\chi(s)\ge\frac18$, and $\log(1+\theta)\ge\theta-\theta^2$ for $|\theta|\le\frac12$, so Jensen's
inequality gives
\[
\E_{s\in X}\varphi(s)\ge\exp\Bigl(\sum_{\chi\in\Lambda}\E_{s\in X}\bigl(\theta_\chi(s)-\theta_\chi(s)^2\bigr)\Bigr)\ge e^{|\Lambda|/16}.
\]
Hence $e^{|\Lambda|/16}|X|\le\sum_{x\in G}\varphi(x)=|G|$, that is,
\[
|\Lambda|\le16\log\bigl(|G|/|X|\bigr)\le16\bigl(n\log(1/\alpha)+1\bigr).
\]

\emph{The Bohr set.} Let $\gamma_0$ be the trivial character, $\Gamma=\Lambda\cup\{\gamma_0\}$, $\rho=\delta/|\Gamma|$ and
$B=\Bohr(\Gamma,\rho)$, and let $t\in B$. If $\gamma=\prod_{\chi\in\Lambda}\chi^{e_\chi}\in\Spec_{1/2}(\mu_X)$, then
$|1-\gamma(t)|\le\sum_{\chi\in\Lambda}|1-\chi(t)|\le|\Lambda|\rho\le\delta$, by the inequalities $|1-zz'|\le|1-z|+|1-z'|$ and
$|1-\overline z|=|1-z|$ for complex numbers $z,z'$ of modulus one. By Parseval's identity and~\eqref{eq:globaloff},
\[
\|\tau_tg-g\|_2^2=\frac1{|G|}\sum_\gamma|\widehat g(\gamma)|^2|\gamma(t)-1|^2\le\delta^2\|g\|_2^2+4\cdot11\delta^2=45\delta^2,
\]
which proves~\eqref{eq:globalgoal}. Finally, $\log(1/\alpha)\le u$ and $n\le30M\le C\eps^{-2}u$, so that
$|\Gamma|\le1+16(nu+1)\le C\eps^{-2}u^2$ and $\rho=\delta/|\Gamma|\ge c\eps^3u^{-2}$. \qed

\subsection{Proof of Theorem~\ref{thm:bogolyubov}}

Let $B=\Bohr(\Gamma,\rho)$ be the Bohr set given by Theorem~\ref{thm:global} with $\eps=1/4$. It has the rank and radius
required in Theorem~\ref{thm:bogolyubov}. Let $t\in B$. Since $P$ and $\tau_tP$ are probability measures and
$\min(a,b)=\frac12(a+b-|a-b|)$,
\[
\sum_x\min\bigl(P(x),P(x+t)\bigr)=1-\tfrac12\|\tau_tP-P\|_1\ge\tfrac78.
\]
Hence, by the Cauchy--Schwarz inequality,
\[
\sum_xP(x)P(x+t)\ge\sum_x\min\bigl(P(x),P(x+t)\bigr)^2\ge\frac1{|G|}\Bigl(\sum_x\min\bigl(P(x),P(x+t)\bigr)\Bigr)^2
\ge\frac{49}{64|G|}.
\]
Since $|A|^4P(x)$ is the number of $(a_1,\dots,a_4)\in A^4$ with $a_1+\dots+a_4=x$, the left-hand side equals $|A|^{-8}$
times the number of $(a_1,\dots,a_8)\in A^8$ with $a_1+a_2+a_3+a_4-a_5-a_6-a_7-a_8=t$. This number is therefore at least
$\frac{49}{64}|A|^8/|G|\ge\frac12\alpha^8|G|^7$.

Clearly $\Gamma^\perp\subseteq B$, and $\Gamma^\perp$ is a subgroup of $G$. If $\ell G=0$, then every character takes values
in the $\ell$-th roots of unity, so its kernel has index at most $\ell$. As $\Gamma^\perp$ is the intersection of the kernels
of the characters in $\Gamma$, it has index at most $\ell^{|\Gamma|}$. If $G=\Fq_p^n$, these kernels are subspaces of
codimension at most one, so $\Gamma^\perp$ is a subspace of codimension at most $|\Gamma|$. \qed

\begin{remark}[Deduction from Theorem~\ref{thm:fourfold}]\label{rem:direct}
The inclusion $B\subseteq4A-4A$, without the count of representations, is also a special case of
Theorem~\ref{thm:fourfold}. Take $S=\Bohr(\{\gamma_0\},2)=G$, $W=G$, $\sigma=\mu_A$, $P_1=P_2=P_3=A$, $L=-4A$ and
$\eps=1/2$. Then $v=u$, and since $|A+w\cdot G|\le|G|$ we may take $K=1/\alpha$. Here $F(t)=\P(Y-t\in4A)$, where $Y$ is the
sum of four independent uniform elements of $A$, so that $F(0)=1$, and $F(t)>0$ implies $t\in4A-4A$.
Theorem~\ref{thm:fourfold} therefore gives a Bohr set of rank $O(u^2)$ and radius $\Omega(u^{-2})$ on which $F\ge1/2$, and
hence inside $4A-4A$. The direct argument above is shorter, and its $L^1$ conclusion is what gives the count of
representations.
\end{remark}

\section{Translation-invariant equations}\label{sec:equations}

In this section we prove Theorem~\ref{thm:main} and Corollary~\ref{cor:quarter}. Fix $k\ge4$, nonzero integers
$a_1,\dots,a_k$ with $a_1+\dots+a_k=0$, and $b\in\{1,3\}$ with $2(b+1)\le k$, and write $l=b+1$. Put $Q=|a_1a_2\cdots a_k|$,
$q_i=Q/a_i$ (so that $a_iq_i=Q$), and $\kappa=1/(100k)$. Throughout, $p>\max_i|a_i|$ is a prime, so that every $a_i$, $q_i$
and $Q$ is invertible modulo $p$, and $G=\Z/p\Z$. A \emph{distinct solution} is a solution of~\eqref{eq:main} in $G$ with
pairwise distinct coordinates.

The overall strategy is that of Schoen~\cite{Sch23,Sch24}. Lemma~\ref{lem:dichotomy} is his dichotomy, in the form we need,
with $l$ variables on each side. Proposition~\ref{prop:increment} is one density increment step, in which the inner iteration
uses Corollary~\ref{cor:twofold} (for $b=1$) or Theorem~\ref{thm:fourfold} (for $b=3$).

\subsection{Schoen's dichotomy}

\begin{lemma}\label{lem:dichotomy}
Let $A'\subseteq G$ be a set without distinct solutions. Let $X_1,\dots,X_{2l}\subseteq A'$ be nonempty, and let
$w_{2l+1},\dots,w_k\in A'$ be pairwise distinct elements not in $X_1\cup\dots\cup X_{2l}$. Let $x_1,\dots,x_{2l}$ be
independent, with $x_i$ uniform on $X_i$, and let
\[
Y=\sum_{i=1}^la_ix_i,\qquad Y'=-\sum_{i=l+1}^{2l}a_ix_i-\sum_{i=2l+1}^ka_iw_i.
\]
Suppose that $Y$ and $Y'$ take values in a set $W_0\subseteq G$ with $|W_0|\le1.01V$, that $|X_i|\ge m_2$ for all $i\le2l$,
and that $|X_{l+1}|\ge m_1$. Then there are $Y_*\in\{Y,Y'\}$ and $L\subseteq-W_0$ with $|L|\le0.55V$ such that
\[
\P(Y_*\in-L)\ge1-\frac{l^2}{m_2}-\frac{2l^2V}{m_1m_2}.
\]
\end{lemma}

\begin{proof}
Let $H$ be the set of values $\sum_{i\le l}a_ix_i$ with $x_i\in X_i$ pairwise distinct. Then $H\subseteq W_0$. For every
$z\in H$ fix such a representation $z=\sum_{i\le l}a_ix_i^{(z)}$.

Suppose first that $|H|\le0.55V$, and take $Y_*=Y$ and $L=-H$. Then
\[
\P(Y_*\in-L)\ge\P(x_1,\dots,x_l\text{ pairwise distinct})\ge1-\sum_{i<i'\le l}\P(x_i=x_{i'})\ge1-l^2/m_2.
\]

Suppose now that $|H|>0.55V$, and take $Y_*=Y'$ and $L=-(W_0\setminus H)$. Then $|L|\le1.01V-0.55V<0.55V$ and
$\P(Y_*\in-L)=1-\P(Y'\in H)$. If $Y'=z\in H$, the tuple
$(x_1^{(z)},\dots,x_l^{(z)},x_{l+1},\dots,x_{2l},w_{2l+1},\dots,w_k)$ is a solution of~\eqref{eq:main} with all coordinates in
$A'$. Its first $l$ coordinates are pairwise distinct, and the $w_i$ are pairwise distinct and differ from all the other
coordinates. Since $A'$ has no distinct solutions, either $x_j=x_{j'}$ for some $l<j<j'\le2l$, or $x_j=x_i^{(z)}$ for some
$i\le l<j$. The first event has probability at most $l^2/m_2$. Now fix $i\le l<j$ and $z\in H$, and choose
$j'\in(l,2l]\setminus\{j\}$ with $l+1\in\{j,j'\}$, which is possible as $l\ge2$. Conditionally on all $x_{i'}$ with
$i'\ne j'$, the event $Y'=z$ determines $x_{j'}$, because $a_{j'}$ is invertible modulo $p$. Hence
\[
\P\bigl(Y'=z,\ x_j=x_i^{(z)}\bigr)\le\frac{\P(x_j=x_i^{(z)})}{|X_{j'}|}\le\frac1{|X_j|\,|X_{j'}|}\le\frac1{m_1m_2}.
\]
Summing over $z\in H$, of which there are at most $1.01V$, and over the $l^2$ pairs $(i,j)$, we obtain
$\P(Y'\in H)\le l^2/m_2+2l^2V/(m_1m_2)$.
\end{proof}

\subsection{One density increment}

\begin{proposition}\label{prop:increment}
There is $C_0=C_0(\ba)$ such that the following holds. Let $B\subseteq G$ be a regular Bohr set of rank $d$ and radius
$\rho\le2$, and let $A\subseteq B$ be a set without distinct solutions, of density $\alpha=|A|/|B|>0$. Put $u=\log(e/\alpha)$
and suppose that
\begin{equation}\label{eq:sizehyp}
|B|\ge(C_0d/\alpha)^{C_0d}.
\end{equation}
Then there are a real number $t$ with $\log(1+\kappa)\le t\le u$, a regular Bohr set $B^+$ of rank $d^+$ and radius
$\rho^+\le\rho$, and $y\in G$, such that $|(A-y)\cap B^+|\ge\alpha e^{t/2}|B^+|$,
\begin{equation}\label{eq:rankcost}
d^+\le\begin{cases}d+C_\ba\,u^{3/2}t^{3/2}&(b=1),\\ d+C_\ba\,ut\log^2(2u)&(b=3),\end{cases}
\end{equation}
and
\begin{equation}\label{eq:radcost}
\log(\rho/\rho^+)\le C_\ba\log(2+d+u).
\end{equation}
\end{proposition}

The set $(A-y)\cap B^+$ again has no distinct solutions, by translation invariance.

\begin{proof}
We write $c_\ba,C_\ba$ for positive constants depending only on $\ba$ (and $b$), whose values may change from line to line.
The constants $C_0$ and $C_2$ below are of this kind, and are assumed to be sufficiently large.

\emph{Step 1: scales and a common centre.} By Lemma~\ref{lem:bohr}(iii) there is $\delta_0\in[\delta_1/2,\delta_1]$, where
$\delta_1=\kappa/(24dQ)$, such that $D_0:=B_{\delta_0}$ is regular. There is then $\nu\in[\nu_1/2,\nu_1]$, where
$\nu_1=1/(10^4kd)$, such that $E:=(D_0)_\nu$ is regular. Let $V=|D_0|$ and $V'=|E|$. By Lemma~\ref{lem:bohr}(ii),
$V'\ge(\nu\delta_0/4)^{3d}|B|\ge(c_\ba/d)^{6d}|B|$, so if $C_0$ is large enough then~\eqref{eq:sizehyp} gives
\begin{equation}\label{eq:Vbig}
\alpha^2V'\ge10^6k^2.
\end{equation}
We call the indices $1$ and $l+1$ \emph{broad}, and the other indices in $\{1,\dots,k\}$ \emph{narrow}. Let $C_i=q_i\cdot D_0$
for broad $i$ and $C_i=q_i\cdot E$ for narrow $i$. By Lemma~\ref{lem:bohr}(v) these are regular Bohr sets of rank $d$ and
radius at least $\nu\delta_0\rho\ge c_\ba\rho/d^2$, with $|C_i|=V$ for broad $i$ and $|C_i|=V'$ for narrow $i$. By
Lemma~\ref{lem:bohr}(i), $C_i\subseteq B_\xi$ with $\xi=Q\delta_0\le\kappa/(24d)$, and by regularity
$|B_{1+\xi}|\le(1+12d\xi)|B|\le|B|/(1-\kappa)$.

Each function $\one_A*\mu_{C_i}$ has total mass $|A|$ and is supported on $A+C_i\subseteq B_{1+\xi}$. Hence there is
$x\in G$ with
\[
\sum_{i=1}^k(\one_A*\mu_{C_i})(x)\ge\frac{k|A|}{|B_{1+\xi}|}\ge k(1-\kappa)\alpha.
\]
Recall that $(\one_A*\mu_{C_i})(y)=|A\cap(y+C_i)|/|C_i|$. If $\|\one_A*\mu_{C_i}\|_\infty\ge(1+\kappa)\alpha$ for some $i$,
the proposition holds with $B^+=C_i$, a suitable $y$, and $t=2\log(1+\kappa)\le u$; then $d^+=d$ and
$\log(\rho/\rho^+)\le\log(d^2/c_\ba)$. Otherwise every term in the sum is less than $(1+\kappa)\alpha$, so that
$(\one_A*\mu_{C_i})(x)\ge k(1-\kappa)\alpha-(k-1)(1+\kappa)\alpha\ge(1-2k\kappa)\alpha=0.98\alpha$ for every $i$. Let
$A'=A-x$. By translation invariance $A'$ has no distinct solutions, and $|A'\cap C_i|\ge0.98\alpha|C_i|$ for every $i$.

\emph{Step 2: the concentrated side.} Since $|A'\cap C_i|\ge0.98\alpha V'\ge k$ by~\eqref{eq:Vbig}, we may choose pairwise
distinct $w_i\in A'\cap C_i$ for $2l<i\le k$. For $i\le2l$ let $X_i=(A'\cap C_i)\setminus\{w_{2l+1},\dots,w_k\}$, so that
$|X_i|\ge0.98\alpha|C_i|-k\ge0.9\alpha|C_i|$ by~\eqref{eq:Vbig}. We have $a_i\cdot C_i=Q\cdot D_0$ for broad $i$ and
$a_i\cdot C_i=Q\cdot E=Q\cdot(D_0)_\nu$ for narrow $i$, and these sets are symmetric. By Lemma~\ref{lem:bohr}(i), the random
variables $Y,Y'$ of Lemma~\ref{lem:dichotomy} (with $x_i$ uniform on $X_i$) take values in $W_0:=Q\cdot(D_0)_{1+k\nu}$. By
regularity of $D_0$ and Lemma~\ref{lem:bohr}(v), $|W_0|=|(D_0)_{1+k\nu}|\le(1+12dk\nu)V\le1.01V$. Apply
Lemma~\ref{lem:dichotomy} with $m_1=0.9\alpha V$ and $m_2=0.9\alpha V'$ (note that $|X_{l+1}|\ge0.9\alpha V$, as $l+1$ is
broad). Since $l\le4$, by~\eqref{eq:Vbig} it yields $Y_*\in\{Y,Y'\}$ and $L\subseteq-W_0$ with $|L|\le0.55V$ and
\[
\P(Y_*\in-L)\ge1-\frac{l^2}{0.9\alpha V'}-\frac{2l^2}{0.81\alpha^2V'}\ge0.999.
\]
The variable $Y_*$ is a sum of $l=b+1$ independent terms, one broad and $b$ narrow. If $Y_*=Y$, let $c=a_1$,
$X_*=a_1\cdot X_1$ and $P_i=a_{i+1}\cdot X_{i+1}$ for $1\le i\le b$. If $Y_*=Y'$, let $c=-a_{l+1}$, $X_*=c\cdot X_{l+1}$,
$P_1=z_1+(-a_{l+2})\cdot X_{l+2}$ with $z_1=-\sum_{i>2l}a_iw_i$, and $P_i=(-a_{l+1+i})\cdot X_{l+1+i}$ for $2\le i\le b$. Since
multiplication by a nonzero residue is injective, $Y_*$ has distribution $\sigma_0*\mu_{P_1}*\dots*\mu_{P_b}$ with
$\sigma_0=\mu_{X_*}$, and therefore
\begin{equation}\label{eq:peak}
(\sigma_0*\mu_{P_1}*\dots*\mu_{P_b}*\one_L)(0)=\P(-Y_*\in L)\ge0.999.
\end{equation}
Moreover, writing $z_i=0$ in all other cases, we have
\begin{equation}\label{eq:sets}
|X_*|\ge0.9\alpha V,\qquad |P_i|\ge0.9\alpha V',\qquad X_*\subseteq Q\cdot D_0,\qquad P_i\subseteq z_i+Q\cdot E,
\end{equation}
$z_1\in(k-2l)(Q\cdot E)\subseteq Q\cdot(D_0)_{k\nu}$ (a $(k-2l)$-fold sumset), and $X_*=c\cdot X_{i_*}$ with
$X_{i_*}\subseteq A'$, $i_*\in\{1,l+1\}$ and $c\in\{a_1,-a_{l+1}\}$.

\emph{Step 3: a common domain.} Let $\Theta=C_2u^3$, and choose $\zeta\in[\zeta_1/2,\zeta_1]$, where $\zeta_1=1/(24d\Theta)$,
such that $E_\zeta$ is regular. Let $S=Q\cdot E_\zeta$, a regular Bohr set of rank $d$ and radius
$\zeta\nu\delta_0\rho\ge c_\ba\rho/(d^3u^3)$. Let $W=Q\cdot(D_0)_{1+4k\nu}$, so that $|W|\le(1+48dk\nu)V\le1.01V$. We
record three facts.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $i$ and every integer $w$ with $1\le|w|\le\Theta$, we have $|P_i+w\cdot S|\le(3/\alpha)|P_i|$. Indeed,
$P_i+w\cdot S\subseteq z_i+Q\cdot(E+E_{|w|\zeta})\subseteq z_i+Q\cdot E_{1+|w|\zeta}$. Since $|w|\zeta\le1/(24d)$,
regularity of $E$ gives $|E_{1+|w|\zeta}|\le2V'\le(3/\alpha)|P_i|$.
\item For every $t\in S$ we have $t-(L+P_1+\dots+P_b)\subseteq W$, because $t\in Q\cdot(D_0)_{\zeta\nu}$,
$-L\subseteq W_0=Q\cdot(D_0)_{1+k\nu}$, $-P_i\subseteq-z_i+Q\cdot(D_0)_\nu$ and $-z_1\in Q\cdot(D_0)_{k\nu}$, so the sum lies
in $Q\cdot(D_0)_{1+(2k+b+1)\nu}\subseteq W$.
\item $X_*+jS\subseteq Q\cdot(D_0)_{1+j\zeta\nu}\subseteq W$ for $0\le j\le\Theta$, where $jS$ is the $j$-fold sumset.
\end{enumerate}
We use $K=3/\alpha$ throughout; note that $\log(2K)=\log(6/\alpha)\le3u$.

\emph{Step 4: the inner iteration.} Let $v_j=u2^{-j}$, and let $J_0$ be the least $j$ with $v_j\le2\log(1+\kappa)$. Then
$J_0\ge1$, $2^{J_0}\le u/\log(1+\kappa)\le200ku$, and $v_j>\log(1+\kappa)$ for all $j\le J_0$. Let
\[
\eps_j=\begin{cases}c_*2^{-j/8}&(b=1),\\ c_*/(J_0+1)&(b=3),\end{cases}\qquad c_*=1/400,
\]
so that $\sum_{j=0}^{J_0}\eps_j\le0.04$. We construct probability measures $\sigma_0,\sigma_1,\dots$, starting from
$\sigma_0=\mu_{X_*}$. Suppose that $\sigma_j$ has been constructed for some $j\le J_0$, that it is supported on $X_*+jS$, and
that
\begin{equation}\label{eq:supbound}
\|\sigma_j\|_\infty\le\frac{e^{v_j}}{0.9V}.
\end{equation}
For $j=0$ this holds by~\eqref{eq:sets}, since $1/\alpha\le e^{u}=e^{v_0}$. Consider Setting~\ref{set:main} with $S$,
$P_1,\dots,P_b$, $L$, $W$ as above and $\sigma=\sigma_j$. Condition~\eqref{eq:W} holds by Step~3(b),(c), since
$j\le J_0\le\log_2(200ku)\le\Theta$. The associated parameter satisfies
\[
v^{(j)}:=\log\bigl(2|W|\,\|\sigma_j\|_\infty\bigr)\le\log\Bigl(\frac{2.02V\,e^{v_j}}{0.9V}\Bigr)\le v_j+1.
\]
Apply Corollary~\ref{cor:twofold} (if $b=1$) or Theorem~\ref{thm:fourfold} (if $b=3$) with $\eps=\eps_j$ and $K=3/\alpha$.
The doubling hypotheses hold by Step~3(a), provided $C_2$ is large enough. For $b=1$ only $w=\pm1$ are needed. For $b=3$ we
need $|w|\le2M_j$ with $M_j=\lceil C'v^{(j)}/\eps_j^2\rceil\le C_\ba u\log^2(2u)\le\Theta/2$, where $C'$ is the constant
of Theorem~\ref{thm:fourfold}. We obtain a regular Bohr set
$T_j\subseteq S$ such that, writing $F_j=\sigma_j*\mu_{P_1}*\dots*\mu_{P_b}*\one_L$ and $h_t$ as in Setting~\ref{set:main},
\[
|F_j(t)-F_j(0)|\le\eps_j\qquad\text{for all }t\in T_j.
\]
Since $T_j$ is symmetric, $\ip{\sigma_j*\mu_{T_j}}{h_0}=\E_{t\in T_j}\ip{\sigma_j}{h_t}=\E_{t\in T_j}F_j(t)$, and hence
\begin{equation}\label{eq:peakkept}
\ip{\sigma_j*\mu_{T_j}}{h_0}\ge F_j(0)-\eps_j.
\end{equation}
If $\|\one_{X_*}*\mu_{T_j}\|_\infty\ge\alpha e^{v_j/2}$, we stop. Otherwise we set $\sigma_{j+1}=\sigma_j*\mu_{T_j}$, which is
supported on $X_*+(j+1)S$. Since convolution with a probability measure does not increase the supremum norm,
\[
\|\sigma_{j+1}\|_\infty=\bigl\|(\sigma_0*\mu_{T_j})*\mu_{T_0}*\dots*\mu_{T_{j-1}}\bigr\|_\infty\le\|\sigma_0*\mu_{T_j}\|_\infty
=\frac{\|\one_{X_*}*\mu_{T_j}\|_\infty}{|X_*|}<\frac{\alpha e^{v_j/2}}{0.9\alpha V}=\frac{e^{v_{j+1}}}{0.9V},
\]
so~\eqref{eq:supbound} holds for $j+1$. Note that $F_{j+1}(0)=\ip{\sigma_{j+1}}{h_0}$, so by~\eqref{eq:peak}
and~\eqref{eq:peakkept}, $F_j(0)\ge0.999-\sum_{i<j}\eps_i$ for every stage $j$ that is reached.

The process stops at some stage $j\le J_0$. Indeed, let $j$ be a stage that is reached. By~\eqref{eq:peakkept},
$\ip{\sigma_j*\mu_{T_j}}{h_0}\ge0.999-\sum_{i\le j}\eps_i\ge0.95$. On the other hand $\sum_xh_0(x)=|L|$, and
$\|\sigma_j*\mu_{T_j}\|_\infty\le\|\one_{X_*}*\mu_{T_j}\|_\infty/|X_*|$ as above. Hence
\[
\|\one_{X_*}*\mu_{T_j}\|_\infty\ge\frac{0.95\,|X_*|}{|L|}\ge\frac{0.95\cdot0.9\,\alpha V}{0.55V}>1.55\alpha.
\]
Since $\alpha e^{v_{J_0}/2}\le(1+\kappa)\alpha<1.55\alpha$, the stopping condition holds at the latest at stage $J_0$.

\emph{Step 5: conclusion.} Let $j\le J_0$ be the stage at which the process stops, and let $t=v_j$. Then
$\log(1+\kappa)<t\le u$, and there is $y'$ with $|X_*\cap(y'+T_j)|\ge\alpha e^{t/2}|T_j|$. Recall that $X_*=c\cdot X_{i_*}$
with $X_{i_*}\subseteq A'=A-x$. Let $B^+=c^{-1}\cdot T_j$. By Lemma~\ref{lem:bohr}(v), this is a regular Bohr set with the
same rank, radius and size as $T_j$. Applying the automorphism $z\mapsto c^{-1}z$, we obtain
\[
|(A-x)\cap(c^{-1}y'+B^+)|\ge|X_{i_*}\cap(c^{-1}y'+B^+)|\ge\alpha e^{t/2}|B^+|,
\]
which is the required density increment with $y=x+c^{-1}y'$. Moreover $\rho^+=\rad T_j\le\rad S\le\rho$.

It remains to estimate the rank and the radius. We have $v^{(j)}\le t+1\le C_\ba t$, since $t>\log(1+\kappa)$. We also have
$\log(2K)\le3u$, $J_0+1\le C_\ba\log(2u)$, and $\eps_j^{-1}\le C_\ba u$. If $b=1$, Corollary~\ref{cor:twofold} gives
\[
d^+\le d+C\eps_j^{-4}\bigl(v^{(j)}\bigr)^2\log(2K)\le d+C_\ba2^{j/2}t^2u=d+C_\ba u^{3/2}t^{3/2},
\]
since $2^j=u/t$. If $b=3$, Theorem~\ref{thm:fourfold} gives
$d^+\le d+C\eps_j^{-2}v^{(j)}\log(2K)\le d+C_\ba ut\log^2(2u)$. In both cases the radius bounds of
Corollary~\ref{cor:twofold} and Theorem~\ref{thm:fourfold}, together with $\rad S\ge c_\ba\rho/(d^3u^3)$, give
$\rho^+\ge c_\ba\rho/(d^5u^{11})$, which implies~\eqref{eq:radcost}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:quarter}}

Let $A\subseteq[N]$ contain no solution of~\eqref{eq:main} with pairwise distinct coordinates. We take $b=3$ for
Theorem~\ref{thm:main} (where $k\ge8$) and $b=1$ for Corollary~\ref{cor:quarter} (where $k\ge4$). By Bertrand's postulate
there is a prime $p$ with $N\sum_i|a_i|<p\le2N\sum_i|a_i|$, and for large $N$ we have $p>\max_i|a_i|$. We regard $A$ as a
subset of $G=\Z/p\Z$. If $x_1,\dots,x_k\in A$ satisfy $\sum_ia_ix_i\equiv0\pmod p$, then, since
$\sum_ia_ix_i=\sum_ia_i(x_i-1)$ has absolute value at most $(N-1)\sum_i|a_i|<p$, we have $\sum_ia_ix_i=0$ in $\Z$. Hence $A$
has no distinct solutions in $G$.

Let $B_0=\Bohr(\{\gamma_0\},2)=G$, a regular Bohr set of rank $d_0=1$ and radius $\rho_0=2$, let $A_0=A$ and
$\alpha_0=|A|/p$, and put $U=\log(e/\alpha_0)$. As long as~\eqref{eq:sizehyp} holds for $(B_i,A_i)$, we apply
Proposition~\ref{prop:increment} and set $B_{i+1}=B^+$ and $A_{i+1}=(A_i-y)\cap B^+$. In this way we obtain regular Bohr sets
$B_i$ of rank $d_i$ and radius $\rho_i\le2$, and sets $A_i\subseteq B_i$ without distinct solutions, of densities $\alpha_i$,
with
\[
\log(\alpha_{i+1}/\alpha_i)\ge t_i/2,\qquad \log(1+\kappa)\le t_i\le u_i:=\log(e/\alpha_i)\le U,
\]
and with $d_{i+1}$ and $\rho_{i+1}$ satisfying~\eqref{eq:rankcost} and~\eqref{eq:radcost}. Since $\alpha_i\le1$,
\[
\sum_{i<s}t_i\le2\log(\alpha_s/\alpha_0)\le2U\qquad\text{and hence}\qquad s\le2U/\log(1+\kappa)
\]
for every $s$ for which $B_s$ is defined. In particular the process terminates, at some step $s$ for
which~\eqref{eq:sizehyp} fails. By Lemma~\ref{lem:bohr}(ii) we then have
\begin{equation}\label{eq:end}
(\rho_s/2\pi)^{d_s}p\le|B_s|<(C_0d_s/\alpha_s)^{C_0d_s}.
\end{equation}

We now bound $d_s$ and $\rho_s$. If $b=3$, then~\eqref{eq:rankcost} gives
$d_s\le1+C_\ba\sum_{i<s}u_it_i\log^2(2u_i)\le1+2C_\ba U^2\log^2(2U)$. If $b=1$, then, using $t_i\le u_i\le U$,
\[
d_s\le1+C_\ba\sum_{i<s}u_i^{3/2}t_i^{3/2}\le1+C_\ba U^2\sum_{i<s}t_i\le1+2C_\ba U^3.
\]
The same bounds hold for every $d_i$ with $i\le s$, so~\eqref{eq:radcost} and the bound on $s$ give
$\log(2/\rho_s)\le\sum_{i<s}C_\ba\log(2+d_i+u_i)\le C_\ba U\log(2U)$. Taking logarithms in~\eqref{eq:end}, and using
$\log(1/\alpha_s)\le\log(1/\alpha_0)\le U$, we get
\[
\log p\le d_s\log(2\pi/\rho_s)+C_0d_s\log(C_0d_s/\alpha_s)\le C_\ba d_s\bigl(\log(2/\rho_s)+\log(2d_s)+U\bigr),
\]
so that
\[
\log p\le C_\ba U^3\log^3(2U)\quad(b=3),\qquad \log p\le C_\ba U^4\log(2U)\quad(b=1).
\]
If $U\ge\log p$, the following bounds hold trivially. Otherwise $\log(2U)\le2\log\log p$, and we obtain
$U\ge c_\ba(\log p)^{1/3}/\log\log p$ for $b=3$, and $U\ge c_\ba(\log p/\log\log p)^{1/4}$ for $b=1$. Finally
$|A|=\alpha_0p\le e^{1-U}p$, $N<p\le2N\sum_i|a_i|$, and the functions $x\mapsto(\log x)^{1/3}/\log\log x$ and
$x\mapsto(\log x/\log\log x)^{1/4}$ are increasing for large $x$. This proves Theorem~\ref{thm:main} and
Corollary~\ref{cor:quarter}. \qed

\section{Concluding remarks}\label{sec:remarks}

\paragraph{The limit of the method.} In the proof of Theorem~\ref{thm:main}, a density increment by a factor $e^{t/2}$
costs rank about $ut$, up to logarithmic factors, where $u=\log(e/\alpha)$. The factor $t\approx v$ comes from the number of
samples, and it is already linear. The factor $u\approx\log K$ is the cost of a single sample in the Croot--Sisask counting
argument. If the increments are small, there may be $\asymp U$ of them, with $u$ decreasing slowly from $U$ to $1$. Then the
total rank is $\sum_iu_it_i\asymp U^2$, and the term $d\log(1/\alpha)$ in the size condition~\eqref{eq:sizehyp} leads to
$\log N\gtrsim U^3$. Thus the exponent $1/3$ is the natural limit of the present approach, whatever the number of sampled
summands. The exponent $1/2-o(1)$ would be optimal for convex equations, by Behrend's construction. To reach it, it would
suffice that a step with gain $t$ costs rank $t^{1+o(1)}U^{o(1)}$, with the present control of the radius.

\paragraph{Barriers.} Hosseini, Kelley and Lovett~\cite[Theorem~4]{HKL26} showed that, for every fixed $k$,
almost-periodicity of $k$-fold convolutions with respect to a single test can in general only be achieved on subspaces of
codimension at least $c\log^{k/(k-1)}(1/\alpha)$. In the symmetric situation, where $v\asymp\log K\asymp\log(1/\alpha)$,
this means that for a fixed number of summands the rank cannot be $v^{1+o(1)}$. The previous paragraph asks for a cost of this
order in steps with $t\asymp u$. The construction of~\cite{HKL26} lives in $\Fq_2^n$. In Appendix~\ref{app:barrier} we
verify that the twofold obstruction persists in $\Z/p\Z$, even for Bohr sets of radius as small as $e^{-m^2}$, which is the
relevant regime for density increments in the integers. These examples suggest that a proof of the exponent $1/2$ along the
lines of Section~\ref{sec:equations} would have to exploit the particular structure of the test set $L$, which arises from
the two sides of a single forbidden equation, rather than general almost-periodicity.

\paragraph{Fewer variables.} For $4\le k\le7$ we obtain only the exponent $1/4$ (Corollary~\ref{cor:quarter}), since each
side of the equation provides at most two narrow variables. It would be interesting to improve the exponent for these
values of $k$.

\paragraph{The Bogolyubov--Ruzsa lemma.} Theorem~\ref{thm:bogolyubov} shows that $4A-4A$ contains a Bohr set of rank
$O(\log^2(2/\alpha))$ in every finite abelian group. The polynomial Bogolyubov--Ruzsa conjecture predicts rank
$O(\log(2/\alpha))$, already for $2A-2A$. By~\cite[Theorem~4]{HKL26}, this cannot be obtained from the almost-periodicity
of a fixed number of convolutions alone.

\appendix

\section{A twofold obstruction in cyclic groups of prime order}\label{app:barrier}

The following proposition is an analogue in $\Z/p\Z$ of~\cite[Theorem~4]{HKL26} for twofold convolutions. The construction
of~\cite{HKL26} uses Hamming balls in $\Fq_2^n$. Here the role of the Hamming weight is played by a sum of cosines of
lacunary frequencies. The lacunarity is what allows us to treat Bohr sets of very small radius.

\begin{proposition}\label{prop:barrier}
There is an absolute constant $c>0$ such that for every sufficiently large integer $m$ there are a prime $p$, a set
$A\subseteq G=\Z/p\Z$ of density $e^{-\Theta(m)}$, and a set $L\subseteq G$ with the following property. Let
$F=\mu_A*\mu_A*\one_L$. Then $F(0)\ge0.99$, but $(F*\mu_B)(t)\le0.01$ for every $t\in G$ and every regular Bohr set
$B\subseteq G$ of rank at most $cm^2$ and radius at least $e^{-m^2}$.
\end{proposition}

In the notation of Setting~\ref{set:main} this is the case $b=1$, $\sigma=\mu_A$, $P_1=A$, $S=W=G$, in which
$v\asymp\log(2K)\asymp m$. If $T$ is a Bohr set with $|F(t)-F(0)|\le1/2$ for all $t\in T$, then
$(F*\mu_T)(0)\ge0.49$. Hence every regular Bohr set $T$ with this property and radius at least $e^{-m^2}$ has rank greater
than $cm^2$. Thus, in the regime $v\asymp\log(2K)$, twofold estimates must have rank at least of order
$v\log(2K)\asymp v^2$, even in $\Z/p\Z$, for a single test, and for Bohr sets of very small radius. For comparison,
Corollary~\ref{cor:twofold} gives rank $O(m^3)$ and radius $\gg m^{-3}$ here, far above $e^{-m^2}$.

\begin{proof}
Let $C_3$ be a large absolute constant, $n=C_3m^2$, $\beta=m^{-1/2}$, $H=\lceil e^{m^2}\rceil$ and $Q=100nH$, and let
$p>Q^{n+1}$ be a prime. Put $\lambda_i=Q^i$ for $1\le i\le n$, and $\chi_\lambda(x)=e^{2\pi i\lambda x/p}$. We write $\E_G$
for averages over $G$.

\emph{Relation property.} If $c_1,\dots,c_n$ are integers with $|c_i|\le4nH$ and $\sum_ic_i\lambda_i\equiv0\pmod p$, then
all $c_i$ vanish. Indeed $|\sum_ic_iQ^i|<Q^{n+1}<p$, so $\sum_ic_iQ^i=0$ in $\Z$. Since $|c_i|<Q/2$, reducing successively
modulo $Q^2,Q^3,\dots$ shows that $c_1=c_2=\dots=c_n=0$.

\emph{Construction of $A$.} Let $g=\prod_{i=1}^n(1+2\beta\operatorname{Re}\chi_{\lambda_i})$, which is nonnegative for
$m\ge4$. Expanding the product and using the relation property (only coefficients of absolute value at most $2$ occur), we
get
\[
\E_Gg=1,\qquad \E_Gg^2=(1+2\beta^2)^n\le e^{2C_3m},\qquad \E_Gg\overline{\chi_{\lambda_i}}=\beta,\qquad
\E_Gg\overline{\chi_{\lambda_i\pm\lambda_j}}=\beta^2\quad(i\ne j).
\]
Let $T_0=e^{4C_3m}$, and choose $A$ randomly, including each $x$ independently with probability $\min(g(x)/T_0,1)$. For a
frequency $\eta$, the expectation of $T_0\E_G\one_A\overline{\chi_\eta}$ is $\E_G\min(g,T_0)\overline{\chi_\eta}$, which
differs from $\E_Gg\overline{\chi_\eta}$ by at most $\E_Gg\one_{g>T_0}\le\E_Gg^2/T_0\le e^{-2C_3m}$. The real and imaginary
parts of $T_0\E_G\one_A\overline{\chi_\eta}$ have variance at most $T_0/p$. As $p$ is huge, Chebyshev's inequality and a union
bound over $\eta\in\{0\}\cup\{\lambda_i\}\cup\{\lambda_i\pm\lambda_j\}$ give a choice of $A$ with
$|T_0\E_G\one_A\overline{\chi_\eta}-\E_Gg\overline{\chi_\eta}|\le m^{-7}$ for all these $\eta$. Normalizing by
$T_0|A|/p=1+O(m^{-7})$, we obtain
\begin{equation}\label{eq:biasA}
\frac{|A|}p=\frac{1+O(m^{-7})}{T_0},\qquad \widehat{\mu_A}(\lambda_i)=\beta+O(m^{-7}),\qquad
\widehat{\mu_A}(\lambda_i\pm\lambda_j)=\beta^2+O(m^{-7})\quad(i\ne j).
\end{equation}

\emph{The test set.} Let $\vartheta(x)=\sum_{i=1}^n\operatorname{Re}\chi_{\lambda_i}(x)$, let
$L=-\{x:\vartheta(x)\ge n\beta^2/2\}$, and let $Y$ be the sum of two independent uniform elements of $A$. Then
$\E\chi_\eta(Y)=\overline{\widehat{\mu_A}(\eta)}^{\,2}$, so~\eqref{eq:biasA} gives $\E\vartheta(Y)=n\beta^2+O(nm^{-7})$.
Writing $\vartheta^2=\frac12\sum_{i,j}(\operatorname{Re}\chi_{\lambda_i+\lambda_j}+\operatorname{Re}\chi_{\lambda_i-\lambda_j})$,
the diagonal terms contribute at most $n$, and the off-diagonal terms are controlled by~\eqref{eq:biasA}. This gives
$\Var\vartheta(Y)\le n+O(n^2m^{-8})\le2n$. Since $F(0)=\P(-Y\in L)=\P(\vartheta(Y)\ge n\beta^2/2)$, Chebyshev's inequality gives
\[
1-F(0)\le\frac{2n}{(n\beta^2/3)^2}=\frac{18}{n\beta^4}=\frac{18}{C_3}\le0.01.
\]

\emph{Smoothing does not help.} Fix a small absolute constant $\theta>0$, and let $B$ be a regular Bohr set of rank
$d\le cm^2\le n$ and radius $\rho\ge e^{-m^2}$. Consider the graph on $\{1,\dots,n\}$ in which $i\ne j$ are adjacent if
$|\widehat{\mu_B}(\lambda_i+\lambda_j)|\ge\theta$ or $|\widehat{\mu_B}(\lambda_i-\lambda_j)|\ge\theta$. For each edge $e$ fix
$\eta_e\in\{\lambda_i\pm\lambda_j\}$ with $|\widehat{\mu_B}(\eta_e)|\ge\theta$, and let $\mathcal T$ be a spanning forest with
$s$ edges. We claim that $s\le3d$ if $m$ is large enough in terms of $\theta$.

Let $\delta=\theta/(240dH)$. For $x\in B_\delta$, Lemma~\ref{lem:bohr}(iv) gives
\[
|1-\chi_\eta(x)|\,|\widehat{\mu_B}(\eta)|=\bigl|\widehat{\tau_x\mu_B-\mu_B}(\eta)\bigr|\le\|\tau_x\mu_B-\mu_B\|_1\le24d\delta,
\]
so $|1-\chi_{\eta_e}(x)|\le1/(10H)$ for every edge $e$ of $\mathcal T$. Let
$\Fej_H(z)=H^{-1}|\sum_{j=0}^{H-1}z^j|^2=\sum_{|r|<H}(1-|r|/H)z^r$ for $|z|=1$. This is nonnegative, has constant term $1$, and
if $|1-z|\le1/(10H)$ then $|1-z^j|\le1/10$ for $j<H$, so $\operatorname{Re}\sum_{j<H}z^j\ge0.9H$ and $\Fej_H(z)\ge H/2$. Let
$\varphi(x)=\prod_{e\in\mathcal T}\Fej_H(\chi_{\eta_e}(x))\ge0$. Expanding the product, $\varphi$ is a linear combination of
characters $\chi_\eta$ with $\eta=\sum_eb_e\eta_e$ and $|b_e|<H$. Write $\sum_eb_e\eta_e=\sum_vc_v\lambda_v$. Each $c_v$ is a
signed sum of the $b_e$ over the edges at $v$, so $|c_v|\le nH$, and the relation property shows that $\eta\equiv0$ only if all
$c_v$ vanish. Since $\mathcal T$ is a forest, this forces all $b_e$ to vanish: a leaf $v$ lies on exactly one edge $e$, so
$b_e=\pm c_v=0$, and we may remove $e$ and repeat. Hence $\E_G\varphi=1$, and
\[
(H/2)^s|B_\delta|\le\sum_{x\in B_\delta}\varphi(x)\le\sum_{x\in G}\varphi(x)=p.
\]
Let $\rho_0=\min(\rho,2)\ge e^{-m^2}$. Since $B_\delta$ contains the Bohr set with the same frequencies and radius
$\delta\rho_0$, Lemma~\ref{lem:bohr}(ii) gives $|B_\delta|\ge(\delta\rho_0/2\pi)^dp$. Hence
$s\log(H/2)\le d\log(2\pi/(\delta\rho_0))\le d\bigl(2m^2+O(\log m)+\log(1/\theta)\bigr)$. As $\log(H/2)\ge m^2-1$, this
proves the claim. The vertices of the graph that lie on some edge are those in components with at least two vertices, and
there are at most $2s$ of them. Hence the graph has at most $(2s)^2\le36d^2$ edges.

Now let $t\in G$, and let $Y'$ be uniform on $B$ and independent of $Y$. For $\eta=\lambda_i\pm\lambda_j$ with $i\ne j$ we have
$|\E\chi_\eta(Y+Y'-t)|=|\widehat{\mu_A}(\eta)|^2|\widehat{\mu_B}(\eta)|\le2\beta^4|\widehat{\mu_B}(\eta)|$
by~\eqref{eq:biasA}. Expanding $\vartheta^2$ as before, and splitting the off-diagonal pairs into non-adjacent pairs (where
$|\widehat{\mu_B}|<\theta$) and adjacent pairs, we get
\[
\E\vartheta(Y+Y'-t)^2\le n+2\theta\beta^4n^2+144\beta^4d^2.
\]
Since $(F*\mu_B)(t)=\P(t-Y-Y'\in L)=\P(\vartheta(Y+Y'-t)\ge n\beta^2/2)$, Markov's inequality applied to $\vartheta^2$ gives
\[
(F*\mu_B)(t)\le\frac{4\bigl(n+2\theta\beta^4n^2+144\beta^4d^2\bigr)}{n^2\beta^4}=\frac4{C_3}+8\theta+576\Bigl(\frac dn\Bigr)^2\le0.01,
\]
provided $C_3$ is large, $\theta$ is small, and $d\le cm^2=(c/C_3)n$ with $c$ small.
\end{proof}
\section*{Use of AI}

This paper was prepared with substantial help of AI. Based on the notes and conversations with the author, an AI model suggested arguments, wrote down proofs and checked them.

\end{document}